\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{caption}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18} 
\usetikzlibrary{arrows.meta,positioning,calc}

\definecolor{NavyLink}{HTML}{1D3B60}
\definecolor{PlotBlue}{HTML}{1F4E79}
\definecolor{PlotRed}{HTML}{A63628}
\definecolor{PlotTeal}{HTML}{1E6B5C}
\definecolor{PlotSlate}{HTML}{5C6B7A}
\definecolor{PlotAmber}{HTML}{B36B00}
\definecolor{PlotViolet}{HTML}{6B3FA0}

\PassOptionsToPackage{hyphens}{url}
\usepackage[
  colorlinks=true,
  linkcolor=NavyLink,
  citecolor=NavyLink,
  urlcolor=NavyLink,
  pdftitle={Global Sign Structure and Unbounded Parity Reversals of Primon Gases over Number Fields},
  pdfauthor={Chris Heddon}
]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}

\makeatletter
\renewcommand*\l@section[2]{%
  \ifnum \c@tocdepth >\z@
    \addpenalty\@secpenalty
    \addvspace{0.06em \@plus\p@}%
    \setlength\@tempdima{1.5em}%
    \begingroup
      \parindent \z@ \rightskip \@pnumwidth
      \parfillskip -\@pnumwidth
      \leavevmode \bfseries
      \advance\leftskip\@tempdima
      \hskip -\leftskip
      #1\nobreak\hfil \nobreak\hb@xt@\@pnumwidth{\hss #2}\par
    \endgroup
  \fi}
\makeatother

\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\artanh}{artanh}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\disc}{disc}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Zint}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\OK}{\mathcal{O}_K}
\newcommand{\pp}{\mathfrak{p}}
\newcommand{\LeanSym}[1]{\textup{\texttt{\small #1}}}

\newcommand{\valQTempLo}{0.599165608248411041090238632391632379599054}
\newcommand{\valQTempHi}{0.599165608248411041090238632391632379599055}
\newcommand{\valQBetaLo}{1.6689876492133457708276253116187275583706702}
\newcommand{\valQBetaHi}{1.6689876492133457708276253116187275583706703}
\newcommand{\valQiTempLo}{0.683463350316606903043864616465966470767994}
\newcommand{\valQiTempHi}{0.683463350316606903043864616465966470767995}
\newcommand{\valQiBetaLo}{1.4631362450331257187804335426931752811116307}
\newcommand{\valQiBetaHi}{1.4631362450331257187804335426931752811116308}

\newcommand{\valQTempShort}{0.5992}

\newcommand{\valQTempSix}{0.599166}

\newcommand{\valQiTempShort}{0.6835}

\newcommand{\valBaselFour}{6.5797}
\newcommand{\valQiSurplusFour}{9.7703}

\newcommand{\valCatalanSix}{0.915966}
\newcommand{\valQPeakU}{0.9910}
\newcommand{\valQPeakS}{1.1314}
\newcommand{\valQiPeakU}{1.1830}
\newcommand{\valQiPeakS}{1.3096}

\newcommand{\valPrefixTTwo}{0.3897}
\newcommand{\valPrefixTTen}{0.5068}
\newcommand{\valPrefixTForty}{0.5515}
\newcommand{\valPrefixTFiveHundred}{0.5853}
\newcommand{\valPrefixGapFiveHundred}{0.0138}
\newcommand{\valPrefixDichotomyThreshold}{1.26}
\newcommand{\valPrefixDichotomyCube}{2.000376}

\newcommand{\valRealEightThreeEightSurplus}{9.0407}
\newcommand{\valRealEightThreeEightLOne}{0.8690}
\newcommand{\valRealEightThreeEightWOne}{3.424}
\newcommand{\valRealEightThreeEightWTwo}{-0.2143}
\newcommand{\valRealEightThreeEightWThree}{0.005154}
\newcommand{\valRealEightThreeEightWThreeShort}{0.00515}
\newcommand{\valRealEightThreeEightWFour}{-0.4601}
\newcommand{\valRealEightThreeEightROne}{1.3819}
\newcommand{\valRealEightThreeEightRTwo}{2.2314}
\newcommand{\valRealEightThreeEightRThree}{2.4431}
\newcommand{\valFigThreeAMin}{1.07}
\newcommand{\valFigThreeBMin}{2.05}
\newcommand{\valFigThreeBMax}{2.75}

\newcommand{\valRealSeventeenROne}{1.455}
\newcommand{\valRealSeventeenRTwo}{3.387}
\newcommand{\valImagFourTwoTwoBOne}{1.17}
\newcommand{\valImagFourTwoTwoBTwo}{1.62}
\newcommand{\valImagFourTwoTwoBThree}{2.29}
\newcommand{\valImagFourTwoTwoBFour}{5.30}
\newcommand{\valImagFourTwoTwoWOne}{1.670}
\newcommand{\valImagFourTwoTwoWTwo}{-0.2419}
\newcommand{\valImagFourTwoTwoWThree}{0.07575}
\newcommand{\valImagFourTwoTwoWFour}{-0.6948}

\newcommand{\PaperTableBrackets}{%
  \begin{tabular}{@{}ccl@{}}
    \toprule
    Spectrum & Quantity & Strict rational enclosure (width $10^{-42}$ in $T^*$, $10^{-43}$ in $\beta^*$) \\
    \midrule
    $\Q$ & $T^*$ & Lower: $\valQTempLo$ \\
          &       & Upper: $\valQTempHi$ \\[3pt]
    $\Q$ & $\beta^*$ & Lower: $\valQBetaLo$ \\
          &           & Upper: $\valQBetaHi$ \\
    \midrule
    $\Q(i)$ & $T^*$ & Lower: $\valQiTempLo$ \\
             &       & Upper: $\valQiTempHi$ \\[3pt]
    $\Q(i)$ & $\beta^*$ & Lower: $\valQiBetaLo$ \\
             &           & Upper: $\valQiBetaHi$ \\
    \bottomrule
  \end{tabular}%
}

\newcommand{\PaperTableRegularVariation}{%
  \footnotesize
  \begin{tabular}{@{}rrcll@{}}
    \toprule
    $4\alpha$ & Index $\alpha$ & $4\alpha(2\alpha - 1)$ & Eventual sign & Asymptotic regime ($\beta \downarrow c$) \\
    \midrule
    $1$ & $0.2500$ & $-0.5000$ & Negative & $\Delta C \to -\infty$ (if $Z \sim K \delta^{-1/4}$) \\
    $2$ & $0.5000$ & $0.0000$ & Undetermined & Vanishing coefficient; compatible with re-entrance \\
    $3$ & $0.7500$ & $1.5000$ & Positive & $\delta^{1/2}\Delta C \to \tfrac{3}{2} c^2 Z(2c)/K^2$ \\
    $4$ & $1.0000$ & $4.0000$ & Positive & Simple pole: $\Delta C \to 4 c^2 Z(2c)/\kappa^2$ \\
    $6$ & $1.5000$ & $12.0000$ & Positive & $\delta^{-1}\Delta C \to 12 c^2 Z(2c)/K^2$ \\
    $8$ & $2.0000$ & $24.0000$ & Positive & Double pole: $\delta^{-2}\Delta C \to 24 c^2 Z(2c)/K^2$ \\
    $12$ & $3.0000$ & $60.0000$ & Positive & Triple pole: $\delta^{-4}\Delta C \to 60 c^2 Z(2c)/K^2$ \\
    \bottomrule
  \end{tabular}%
}

\newcommand{\PaperTablePrefixes}{%
  \begin{tabular}{@{}rrrrr@{}}
    \toprule
    Prefix length $k$ & Largest prime $p_k$ & $\beta_k$ & $T_k = 1/\beta_k$ & Gap $T^*_{\Q} - T_k$ \\
    \midrule
    $2$ & $3$ & $2.565779$ & $0.389745$ & $0.209420$ \\
    $3$ & $5$ & $2.322217$ & $0.430623$ & $0.168543$ \\
    $5$ & $11$ & $2.135603$ & $0.468252$ & $0.130914$ \\
    $10$ & $29$ & $1.973140$ & $0.506807$ & $0.092359$ \\
    $20$ & $71$ & $1.876631$ & $0.532870$ & $0.066296$ \\
    $40$ & $173$ & $1.813205$ & $0.551510$ & $0.047656$ \\
    $100$ & $541$ & $1.759444$ & $0.568361$ & $0.030804$ \\
    $200$ & $1223$ & $1.732527$ & $0.577192$ & $0.021974$ \\
    $500$ & $3571$ & $1.708421$ & $0.585336$ & $0.013830$ \\
    \bottomrule
  \end{tabular}%
}

\newcommand{\PaperTableTwelveMode}{%
  \footnotesize
  \begin{tabular}{@{}cr rrrr c@{}}
    \toprule
    $t = 2^{-\beta}$ & $300t$ & $\beta(t)$ & $T(t)$ & Witness score & $\Delta C(\beta(t))$ & Sign \\
    \midrule
    $12/25$ & $144$ & $1.058894$ & $0.944382$ & $0.014077$ & $0.003441$ & $+$ \\
    $9/20$ & $135$ & $1.152003$ & $0.868053$ & $-0.026270$ & $-0.009206$ & $-$ \\
    $1/3$ & $100$ & $1.584963$ & $0.630930$ & $0.009248$ & $0.012588$ & $+$ \\
    $1/4$ & $75$ & $2.000000$ & $0.500000$ & $-0.021025$ & $-0.082527$ & $-$ \\
    \bottomrule
  \end{tabular}%
}

\newcommand{\PaperTableRealEightThreeEight}{%
  \footnotesize
  \begin{tabular}{@{}cccr l@{}}
    \toprule
    Inverse temp. $\beta$ & Temp. $T = 1/\beta$ & Sign & Numerical $\Delta C_K(\beta)$ & Position relative to roots \\
    \midrule
    $9/8 = 1.125$ & $8/9 \approx 0.8889$ & $+$ & $+\valRealEightThreeEightWOne$ & Left of $\beta_1 \approx \valRealEightThreeEightROne$ \\
    $7/4 = 1.750$ & $4/7 \approx 0.5714$ & $-$ & $\valRealEightThreeEightWTwo$ & Between $\beta_1$ and $\beta_2$ \\
    $19/8 = 2.375$ & $8/19 \approx 0.4211$ & $+$ & $+\valRealEightThreeEightWThree$ & Positive lobe ($\beta_2 \approx \valRealEightThreeEightRTwo$ to $\beta_3 \approx \valRealEightThreeEightRThree$) \\
    $4 = 4.000$ & $1/4 = 0.2500$ & $-$ & $\valRealEightThreeEightWFour$ & Cold-tail witness (right of $\beta_3$) \\
    \bottomrule
  \end{tabular}%
}

\newcommand{\PaperFigRationalGaussian}{%
  \begin{tikzpicture}
    \begin{axis}[
      name=fig1a,
      width=0.45\textwidth,
      height=5.6cm,
      xmin=0.14, xmax=1.27,
      ymin=-2.05, ymax=10.6,
      xtick={0.2, 0.4, 0.6, 0.8, 1.0},
      ytick={0, 2, 4, 6, 8, 10},
      xlabel={Temperature $T = 1/\beta$},
      ylabel={Contrast $\Delta C(T) = C_+(T) - C_-(T)$},
      title={\small\bfseries (a) Parity heat-capacity contrast},
      grid=major,
      grid style={PlotSlate!15},
      tick label style={font=\scriptsize},
      label style={font=\footnotesize},
      legend style={font=\scriptsize, at={(0.04,0.96)}, anchor=north west, draw=PlotSlate!40, fill=white, inner sep=2.5pt},
    ]
      \addplot[PlotSlate!70, dotted, forget plot] coordinates {(0.14,0) (1.27,0)};
      \addplot[thick, PlotBlue, solid] coordinates {(0.1400,-0.4810) (0.1571,-0.5421) (0.1743,-0.5932) (0.1914,-0.6365) (0.2086,-0.6735) (0.2257,-0.7049) (0.2429,-0.7312) (0.2600,-0.7524) (0.2771,-0.7687) (0.2943,-0.7801) (0.3114,-0.7865) (0.3286,-0.7878) (0.3457,-0.7839) (0.3629,-0.7748) (0.3800,-0.7603) (0.3971,-0.7401) (0.4143,-0.7143) (0.4314,-0.6824) (0.4486,-0.6444) (0.4657,-0.6000) (0.4829,-0.5489) (0.5000,-0.4907) (0.5100,-0.4535) (0.5193,-0.4165) (0.5286,-0.3772) (0.5379,-0.3357) (0.5472,-0.2917) (0.5566,-0.2453) (0.5659,-0.1964) (0.5752,-0.1450) (0.5845,-0.0908) (0.5938,-0.0340) (0.5992,0.0000) (0.6031,0.0255) (0.6124,0.0880) (0.6217,0.1533) (0.6310,0.2217) (0.6403,0.2931) (0.6497,0.3676) (0.6590,0.4454) (0.6683,0.5265) (0.6776,0.6110) (0.6835,0.6662) (0.6869,0.6990) (0.6962,0.7906) (0.7055,0.8859) (0.7148,0.9849) (0.7241,1.0878) (0.7334,1.1946) (0.7428,1.3056) (0.7521,1.4207) (0.7614,1.5401) (0.7707,1.6639) (0.7800,1.7923) (0.7900,1.9354) (0.7981,2.0552) (0.8062,2.1788) (0.8143,2.3062) (0.8224,2.4376) (0.8305,2.5729) (0.8386,2.7124) (0.8467,2.8561) (0.8548,3.0041) (0.8629,3.1566) (0.8710,3.3138) (0.8790,3.4756) (0.8871,3.6424) (0.8952,3.8142) (0.9033,3.9912) (0.9114,4.1736) (0.9195,4.3615) (0.9276,4.5551) (0.9357,4.7547) (0.9438,4.9605) (0.9519,5.1726) (0.9600,5.3914) (0.9650,5.5300) (0.9672,5.5927) (0.9695,5.6559) (0.9717,5.7197) (0.9739,5.7841) (0.9762,5.8490) (0.9784,5.9145) (0.9806,5.9805) (0.9828,6.0471) (0.9851,6.1144) (0.9873,6.1822) (0.9895,6.2506) (0.9918,6.3196) (0.9940,6.3893)};
      \addlegendentry{$\Q$ ($T^* \approx 0.5992$)}
      \addplot[thick, PlotRed, dashed] coordinates {(0.1400,-0.1255) (0.1571,-0.2057) (0.1743,-0.3007) (0.1914,-0.4052) (0.2086,-0.5140) (0.2257,-0.6231) (0.2429,-0.7290) (0.2600,-0.8293) (0.2771,-0.9222) (0.2943,-1.0066) (0.3114,-1.0816) (0.3286,-1.1470) (0.3457,-1.2024) (0.3629,-1.2478) (0.3800,-1.2834) (0.3971,-1.3090) (0.4143,-1.3248) (0.4314,-1.3307) (0.4486,-1.3267) (0.4657,-1.3125) (0.4829,-1.2879) (0.5000,-1.2524) (0.5100,-1.2266) (0.5193,-1.1990) (0.5286,-1.1679) (0.5379,-1.1331) (0.5472,-1.0946) (0.5566,-1.0522) (0.5659,-1.0057) (0.5752,-0.9551) (0.5845,-0.9002) (0.5938,-0.8407) (0.5992,-0.8043) (0.6031,-0.7766) (0.6124,-0.7077) (0.6217,-0.6337) (0.6310,-0.5544) (0.6403,-0.4697) (0.6497,-0.3793) (0.6590,-0.2831) (0.6683,-0.1807) (0.6776,-0.0720) (0.6835,-0.0000) (0.6869,0.0433) (0.6962,0.1655) (0.7055,0.2947) (0.7148,0.4313) (0.7241,0.5755) (0.7334,0.7276) (0.7428,0.8879) (0.7521,1.0566) (0.7614,1.2340) (0.7707,1.4204) (0.7800,1.6162) (0.7900,1.8371) (0.7981,2.0243) (0.8062,2.2192) (0.8143,2.4220) (0.8224,2.6329) (0.8305,2.8520) (0.8386,3.0797) (0.8467,3.3161) (0.8548,3.5615) (0.8629,3.8160) (0.8710,4.0798) (0.8790,4.3533) (0.8871,4.6365) (0.8952,4.9299) (0.9033,5.2336) (0.9114,5.5479) (0.9195,5.8731) (0.9276,6.2094) (0.9357,6.5572) (0.9438,6.9168) (0.9519,7.2885) (0.9600,7.6727) (0.9650,7.9165) (0.9672,8.0269) (0.9695,8.1383) (0.9717,8.2507) (0.9739,8.3641) (0.9762,8.4786) (0.9784,8.5941) (0.9806,8.7107) (0.9828,8.8284) (0.9851,8.9471) (0.9873,9.0670) (0.9895,9.1879) (0.9918,9.3100) (0.9940,9.4332)};
      \addlegendentry{$\Q(i)$ ($T^* \approx 0.6835$)}
      \addplot[only marks, mark=*, mark size=1.9pt, PlotBlue, forget plot] coordinates {(0.5992,0.0000)};
      \addplot[only marks, mark=square*, mark size=1.8pt, PlotRed, forget plot] coordinates {(0.6835,0.0000)};
      \addplot[only marks, mark=o, mark size=2.0pt, thick, PlotBlue, forget plot] coordinates {(1.0000,6.5797)};
      \addplot[only marks, mark=square, mark size=1.9pt, thick, PlotRed, forget plot] coordinates {(1.0000,9.7703)};
      \node[font=\scriptsize, text=PlotBlue, anchor=west] at (axis cs:1.015,6.58) {$2\pi^2/3$};
      \node[font=\scriptsize, text=PlotRed, anchor=west] at (axis cs:1.015,9.77) {$32G/3$};
      \node[font=\scriptsize, text=PlotBlue, anchor=south east] at (axis cs:0.585,0.32) {$T^*_{\Q}$};
      \node[font=\scriptsize, text=PlotRed, anchor=north west] at (axis cs:0.695,-0.28) {$T^*_{\Q(i)}$};
    \end{axis}
    \begin{axis}[
      at={(fig1a.east)},
      anchor=west,
      xshift=1.65cm,
      width=0.45\textwidth,
      height=5.6cm,
      xmin=0.12, xmax=0.98,
      ymin=0.0, ymax=1.64,
      xtick={0.2, 0.4, 0.6, 0.8},
      ytick={0.0, 0.3, 0.6, 0.9, 1.2, 1.5},
      xlabel={Temperature $T = 1/\beta$},
      ylabel={Odd-minus-even excess ($\Q$)},
      title={\small\bfseries (b) Simultaneous first-law peaks ($\Q$)},
      grid=major,
      grid style={PlotSlate!15},
      tick label style={font=\scriptsize},
      label style={font=\footnotesize},
      legend style={font=\scriptsize, at={(0.50,0.97)}, anchor=north, legend columns=2, column sep=5pt, draw=PlotSlate!40, fill=white, inner sep=2.5pt},
    ]
      \addplot[PlotSlate!70, dashed, forget plot] coordinates {(0.5992,0.0) (0.5992,1.24)};
      \addplot[thick, PlotBlue, solid] coordinates {(0.1200,0.7070) (0.1314,0.7117) (0.1427,0.7171) (0.1541,0.7229) (0.1654,0.7291) (0.1768,0.7357) (0.1881,0.7427) (0.1995,0.7500) (0.2108,0.7576) (0.2222,0.7654) (0.2335,0.7734) (0.2449,0.7817) (0.2562,0.7901) (0.2676,0.7987) (0.2789,0.8073) (0.2903,0.8161) (0.3016,0.8250) (0.3130,0.8339) (0.3243,0.8428) (0.3357,0.8518) (0.3470,0.8607) (0.3584,0.8696) (0.3697,0.8783) (0.3811,0.8870) (0.3924,0.8956) (0.4038,0.9040) (0.4151,0.9122) (0.4265,0.9201) (0.4378,0.9279) (0.4492,0.9353) (0.4605,0.9424) (0.4719,0.9492) (0.4832,0.9557) (0.4946,0.9617) (0.5059,0.9672) (0.5173,0.9723) (0.5286,0.9768) (0.5400,0.9808) (0.5514,0.9842) (0.5627,0.9870) (0.5741,0.9891) (0.5854,0.9904) (0.5968,0.9910) (0.5992,0.9910) (0.6081,0.9907) (0.6195,0.9896) (0.6308,0.9876) (0.6422,0.9846) (0.6535,0.9806) (0.6649,0.9755) (0.6762,0.9693) (0.6876,0.9619) (0.6989,0.9533) (0.7103,0.9433) (0.7216,0.9320) (0.7330,0.9193) (0.7443,0.9050) (0.7557,0.8892) (0.7670,0.8717) (0.7784,0.8525) (0.7897,0.8315) (0.8011,0.8086) (0.8124,0.7838) (0.8238,0.7569) (0.8351,0.7279) (0.8465,0.6966) (0.8578,0.6631) (0.8692,0.6271) (0.8805,0.5886) (0.8919,0.5475) (0.9032,0.5036) (0.9146,0.4569) (0.9259,0.4072) (0.9373,0.3543) (0.9486,0.2983) (0.9600,0.2388)};
      \addlegendentry{$U_- - U_+$}
      \addplot[thick, PlotTeal, dashdotted] coordinates {(0.1200,0.1492) (0.1314,0.1871) (0.1427,0.2260) (0.1541,0.2651) (0.1654,0.3042) (0.1768,0.3430) (0.1881,0.3812) (0.1995,0.4188) (0.2108,0.4557) (0.2222,0.4918) (0.2335,0.5271) (0.2449,0.5616) (0.2562,0.5952) (0.2676,0.6279) (0.2789,0.6597) (0.2903,0.6906) (0.3016,0.7205) (0.3130,0.7495) (0.3243,0.7776) (0.3357,0.8047) (0.3470,0.8308) (0.3584,0.8559) (0.3697,0.8801) (0.3811,0.9032) (0.3924,0.9253) (0.4038,0.9463) (0.4151,0.9664) (0.4265,0.9853) (0.4378,1.0032) (0.4492,1.0200) (0.4605,1.0357) (0.4719,1.0503) (0.4832,1.0637) (0.4946,1.0760) (0.5059,1.0871) (0.5173,1.0970) (0.5286,1.1057) (0.5400,1.1132) (0.5514,1.1194) (0.5627,1.1244) (0.5741,1.1280) (0.5854,1.1304) (0.5968,1.1313) (0.5992,1.1314) (0.6081,1.1309) (0.6195,1.1291) (0.6308,1.1259) (0.6422,1.1212) (0.6535,1.1150) (0.6649,1.1073) (0.6762,1.0981) (0.6876,1.0872) (0.6989,1.0748) (0.7103,1.0606) (0.7216,1.0448) (0.7330,1.0273) (0.7443,1.0080) (0.7557,0.9869) (0.7670,0.9639) (0.7784,0.9391) (0.7897,0.9123) (0.8011,0.8835) (0.8124,0.8527) (0.8238,0.8199) (0.8351,0.7849) (0.8465,0.7478) (0.8578,0.7084) (0.8692,0.6667) (0.8805,0.6227) (0.8919,0.5763) (0.9032,0.5274) (0.9146,0.4760) (0.9259,0.4220) (0.9373,0.3653) (0.9486,0.3058) (0.9600,0.2435)};
      \addlegendentry{$S_- - S_+$}
      \addplot[only marks, mark=*, mark size=1.9pt, PlotBlue, forget plot] coordinates {(0.5992,0.9910)};
      \addplot[only marks, mark=triangle*, mark size=2.1pt, PlotTeal, forget plot] coordinates {(0.5992,1.1314)};
      \node[font=\scriptsize, text=PlotSlate, anchor=west] at (axis cs:0.615,0.12) {$T^*_{\Q} \approx 0.5992$};
      \node[font=\scriptsize, text=PlotTeal, anchor=south west] at (axis cs:0.618,1.146) {$S$ peak $1.131$};
      \node[font=\scriptsize, text=PlotBlue, anchor=north east] at (axis cs:0.585,0.62) {$U$ peak $0.991$};
    \end{axis}
  \end{tikzpicture}%
}

\newcommand{\PaperFigPrefixes}{%
  \begin{tikzpicture}
    \begin{axis}[
      name=fig2a,
      width=0.45\textwidth,
      height=5.6cm,
      xmin=1, xmax=41,
      ymin=0.22, ymax=0.64,
      xtick={2, 10, 20, 30, 40},
      ytick={0.25, 0.35, 0.45, 0.55, 0.60},
      xlabel={Number of initial primes $k$},
      ylabel={Unique reversal temperature $T_k$},
      title={\small\bfseries (a) Strict convergence $T_k \uparrow T^*_{\Q}$ ($k^* = 2$)},
      grid=major,
      grid style={PlotSlate!15},
      tick label style={font=\scriptsize},
      label style={font=\footnotesize},
      legend style={font=\scriptsize, at={(0.96,0.06)}, anchor=south east, draw=PlotSlate!40, fill=white, inner sep=2.5pt},
    ]
      \addplot[thick, PlotRed, dashed] coordinates {(1,0.5992) (41,0.5992)};
      \addlegendentry{$T^*_{\Q} \approx 0.5992$}
      \addplot[PlotSlate!80, dotted] coordinates {(1,0.25) (41,0.25)};
      \addlegendentry{Lower bound $1/4$}
      \addplot[thick, PlotBlue, mark=*, mark size=1.15pt] coordinates {(2,0.3897) (3,0.4306) (4,0.4523) (5,0.4683) (6,0.4800) (7,0.4889) (8,0.4962) (9,0.5021) (10,0.5068) (11,0.5110) (12,0.5146) (13,0.5177) (14,0.5206) (15,0.5232) (16,0.5255) (17,0.5276) (18,0.5295) (19,0.5312) (20,0.5329) (21,0.5344) (22,0.5359) (23,0.5372) (24,0.5385) (25,0.5396) (26,0.5407) (27,0.5417) (28,0.5427) (29,0.5437) (30,0.5446) (31,0.5455) (32,0.5463) (33,0.5470) (34,0.5477) (35,0.5484) (36,0.5491) (37,0.5497) (38,0.5503) (39,0.5509) (40,0.5515)};
      \addlegendentry{$T_k$ ($2 \le k \le 40$)}
      \node[font=\scriptsize, text=PlotBlue, anchor=west, align=left] at (axis cs:3.2,0.365) {$k^* = 2$\\$T_2 \approx 0.3897$};
    \end{axis}
    \begin{axis}[
      at={(fig2a.east)},
      anchor=west,
      xshift=1.65cm,
      width=0.45\textwidth,
      height=5.6cm,
      xmin=0.14, xmax=0.96,
      ymin=-1.05, ymax=5.60,
      xtick={0.2, 0.4, 0.6, 0.8},
      ytick={0, 1, 2, 3, 4, 5},
      xlabel={Temperature $T = 1/\beta$},
      ylabel={Prefix contrast $\Delta C_k(T)$},
      title={\small\bfseries (b) Prefix contrast curves ($k = 1, 2, 5, 15, \infty$)},
      grid=major,
      grid style={PlotSlate!15},
      tick label style={font=\scriptsize},
      label style={font=\footnotesize},
      legend style={font=\scriptsize, at={(0.04,0.96)}, anchor=north west, draw=PlotSlate!40, fill=white, inner sep=2.5pt},
    ]
      \addplot[PlotSlate!80, dotted, thick] coordinates {(0.14,0) (0.96,0)};
      \addlegendentry{$k = 1$ ($\Delta C_1 \equiv 0$)}
      \addplot[thick, PlotAmber, dashdotted] coordinates {(0.1400,-0.4156) (0.1519,-0.4308) (0.1638,-0.4365) (0.1757,-0.4344) (0.1875,-0.4262) (0.1994,-0.4130) (0.2113,-0.3960) (0.2232,-0.3760) (0.2351,-0.3535) (0.2470,-0.3292) (0.2588,-0.3035) (0.2707,-0.2767) (0.2826,-0.2491) (0.2945,-0.2211) (0.3064,-0.1927) (0.3183,-0.1643) (0.3301,-0.1359) (0.3420,-0.1078) (0.3539,-0.0801) (0.3658,-0.0529) (0.3777,-0.0263) (0.3896,-0.0004) (0.4014,0.0247) (0.4133,0.0490) (0.4252,0.0725) (0.4371,0.0949) (0.4490,0.1165) (0.4609,0.1370) (0.4728,0.1565) (0.4846,0.1751) (0.4965,0.1927) (0.5084,0.2092) (0.5203,0.2248) (0.5322,0.2395) (0.5441,0.2532) (0.5559,0.2660) (0.5678,0.2779) (0.5797,0.2889) (0.5916,0.2991) (0.6035,0.3085) (0.6154,0.3172) (0.6272,0.3251) (0.6391,0.3323) (0.6510,0.3388) (0.6629,0.3447) (0.6748,0.3500) (0.6867,0.3547) (0.6986,0.3588) (0.7104,0.3625) (0.7223,0.3656) (0.7342,0.3683) (0.7461,0.3706) (0.7580,0.3724) (0.7699,0.3739) (0.7817,0.3750) (0.7936,0.3758) (0.8055,0.3762) (0.8174,0.3764) (0.8293,0.3762) (0.8412,0.3759) (0.8530,0.3753) (0.8649,0.3744) (0.8768,0.3734) (0.8887,0.3721) (0.9006,0.3707) (0.9125,0.3691) (0.9243,0.3674) (0.9362,0.3656) (0.9481,0.3636) (0.9600,0.3615)};
      \addlegendentry{$k = 2$}
      \addplot[thick, PlotTeal, densely dashed] coordinates {(0.1400,-0.4807) (0.1519,-0.5237) (0.1638,-0.5610) (0.1757,-0.5933) (0.1875,-0.6208) (0.1994,-0.6439) (0.2113,-0.6623) (0.2232,-0.6762) (0.2351,-0.6853) (0.2470,-0.6894) (0.2588,-0.6886) (0.2707,-0.6828) (0.2826,-0.6718) (0.2945,-0.6559) (0.3064,-0.6350) (0.3183,-0.6095) (0.3301,-0.5793) (0.3420,-0.5449) (0.3539,-0.5064) (0.3658,-0.4642) (0.3777,-0.4187) (0.3896,-0.3701) (0.4014,-0.3189) (0.4133,-0.2654) (0.4252,-0.2101) (0.4371,-0.1533) (0.4490,-0.0953) (0.4609,-0.0367) (0.4728,0.0224) (0.4846,0.0815) (0.4965,0.1402) (0.5084,0.1983) (0.5203,0.2555) (0.5322,0.3116) (0.5441,0.3661) (0.5559,0.4190) (0.5678,0.4701) (0.5797,0.5191) (0.5916,0.5659) (0.6035,0.6103) (0.6154,0.6524) (0.6272,0.6920) (0.6391,0.7290) (0.6510,0.7634) (0.6629,0.7952) (0.6748,0.8245) (0.6867,0.8511) (0.6986,0.8751) (0.7104,0.8967) (0.7223,0.9157) (0.7342,0.9324) (0.7461,0.9468) (0.7580,0.9589) (0.7699,0.9689) (0.7817,0.9768) (0.7936,0.9828) (0.8055,0.9869) (0.8174,0.9892) (0.8293,0.9899) (0.8412,0.9890) (0.8530,0.9867) (0.8649,0.9830) (0.8768,0.9780) (0.8887,0.9719) (0.9006,0.9647) (0.9125,0.9565) (0.9243,0.9475) (0.9362,0.9376) (0.9481,0.9269) (0.9600,0.9156)};
      \addlegendentry{$k = 5$}
      \addplot[thick, PlotViolet, solid] coordinates {(0.1400,-0.4810) (0.1519,-0.5245) (0.1638,-0.5629) (0.1757,-0.5969) (0.1875,-0.6273) (0.1994,-0.6544) (0.2113,-0.6787) (0.2232,-0.7003) (0.2351,-0.7192) (0.2470,-0.7355) (0.2588,-0.7491) (0.2707,-0.7598) (0.2826,-0.7676) (0.2945,-0.7721) (0.3064,-0.7733) (0.3183,-0.7708) (0.3301,-0.7645) (0.3420,-0.7540) (0.3539,-0.7391) (0.3658,-0.7197) (0.3777,-0.6955) (0.3896,-0.6663) (0.4014,-0.6321) (0.4133,-0.5927) (0.4252,-0.5482) (0.4371,-0.4985) (0.4490,-0.4437) (0.4609,-0.3839) (0.4728,-0.3195) (0.4846,-0.2505) (0.4965,-0.1774) (0.5084,-0.1006) (0.5203,-0.0203) (0.5322,0.0629) (0.5441,0.1484) (0.5559,0.2359) (0.5678,0.3246) (0.5797,0.4141) (0.5916,0.5038) (0.6035,0.5930) (0.6154,0.6813) (0.6272,0.7679) (0.6391,0.8524) (0.6510,0.9343) (0.6629,1.0131) (0.6748,1.0883) (0.6867,1.1595) (0.6986,1.2264) (0.7104,1.2886) (0.7223,1.3460) (0.7342,1.3982) (0.7461,1.4452) (0.7580,1.4868) (0.7699,1.5230) (0.7817,1.5537) (0.7936,1.5791) (0.8055,1.5992) (0.8174,1.6141) (0.8293,1.6240) (0.8412,1.6290) (0.8530,1.6294) (0.8649,1.6253) (0.8768,1.6171) (0.8887,1.6050) (0.9006,1.5892) (0.9125,1.5701) (0.9243,1.5479) (0.9362,1.5230) (0.9481,1.4955) (0.9600,1.4658)};
      \addlegendentry{$k = 15$}
      \addplot[thick, PlotBlue, solid] coordinates {(0.1400,-0.4810) (0.1519,-0.5245) (0.1638,-0.5629) (0.1757,-0.5969) (0.1875,-0.6273) (0.1994,-0.6545) (0.2113,-0.6789) (0.2232,-0.7006) (0.2351,-0.7199) (0.2470,-0.7367) (0.2588,-0.7511) (0.2707,-0.7632) (0.2826,-0.7729) (0.2945,-0.7802) (0.3064,-0.7851) (0.3183,-0.7876) (0.3301,-0.7877) (0.3420,-0.7852) (0.3539,-0.7802) (0.3658,-0.7727) (0.3777,-0.7625) (0.3896,-0.7497) (0.4014,-0.7342) (0.4133,-0.7159) (0.4252,-0.6947) (0.4371,-0.6706) (0.4490,-0.6434) (0.4609,-0.6132) (0.4728,-0.5798) (0.4846,-0.5432) (0.4965,-0.5031) (0.5084,-0.4596) (0.5203,-0.4125) (0.5322,-0.3617) (0.5441,-0.3070) (0.5559,-0.2484) (0.5678,-0.1858) (0.5797,-0.1189) (0.5916,-0.0477) (0.6035,0.0280) (0.6154,0.1083) (0.6272,0.1935) (0.6391,0.2836) (0.6510,0.3788) (0.6629,0.4793) (0.6748,0.5852) (0.6867,0.6968) (0.6986,0.8142) (0.7104,0.9377) (0.7223,1.0674) (0.7342,1.2035) (0.7461,1.3462) (0.7580,1.4959) (0.7699,1.6526) (0.7817,1.8168) (0.7936,1.9886) (0.8055,2.1682) (0.8174,2.3561) (0.8293,2.5526) (0.8412,2.7578) (0.8530,2.9723) (0.8649,3.1964) (0.8768,3.4304) (0.8887,3.6750) (0.9006,3.9304) (0.9125,4.1973) (0.9243,4.4762) (0.9362,4.7677) (0.9481,5.0725) (0.9600,5.3914)};
      \addlegendentry{$k = \infty$ ($\Q$)}
    \end{axis}
  \end{tikzpicture}%
}

\newcommand{\PaperFigRealEightThreeEight}{%
  \begin{tikzpicture}
    \begin{axis}[
      name=fig3a,
      width=0.45\textwidth,
      height=5.6cm,
      xmin=1.05, xmax=4.55,
      ymin=-1.35, ymax=5.85,
      xtick={1.125, 1.75, 2.375, 3.0, 4.0},
      xticklabels={$9/8$, $7/4$, $19/8$, $3$, $4$},
      ytick={-1, 0, 1, 2, 3, 4, 5},
      xlabel={Inverse temperature $\beta = 1/T$},
      ylabel={Contrast $\Delta C_K(\beta)$},
      title={\small\bfseries (a) $\Q(\sqrt{838})$ ($\operatorname{disc} = 3352$) on $[1.07, 4.5]$},
      grid=major,
      grid style={PlotSlate!15},
      tick label style={font=\scriptsize},
      label style={font=\footnotesize},
      legend style={font=\scriptsize, at={(0.96,0.96)}, anchor=north east, draw=PlotSlate!40, fill=white, inner sep=2.5pt},
    ]
      \addplot[PlotSlate!70, dotted, forget plot] coordinates {(1.05,0) (4.55,0)};
      \addplot[thick, PlotBlue, solid] coordinates {(1.0700,5.3748) (1.0835,4.8290) (1.0971,4.3282) (1.1106,3.8694) (1.1241,3.4497) (1.1250,3.4236) (1.1376,3.0663) (1.1512,2.7166) (1.1647,2.3980) (1.1782,2.1083) (1.1918,1.8452) (1.2053,1.6065) (1.2188,1.3904) (1.2324,1.1949) (1.2459,1.0185) (1.2594,0.8594) (1.2729,0.7164) (1.2865,0.5878) (1.3000,0.4727) (1.3203,0.3226) (1.3405,0.1963) (1.3608,0.0908) (1.3811,0.0034) (1.3819,-0.0000) (1.4014,-0.0685) (1.4216,-0.1269) (1.4419,-0.1736) (1.4622,-0.2102) (1.4824,-0.2383) (1.5027,-0.2589) (1.5230,-0.2733) (1.5432,-0.2823) (1.5635,-0.2868) (1.5838,-0.2875) (1.6041,-0.2850) (1.6243,-0.2799) (1.6446,-0.2726) (1.6649,-0.2636) (1.6851,-0.2533) (1.7054,-0.2419) (1.7257,-0.2297) (1.7459,-0.2169) (1.7500,-0.2143) (1.7662,-0.2038) (1.7865,-0.1905) (1.8068,-0.1772) (1.8270,-0.1639) (1.8473,-0.1509) (1.8676,-0.1381) (1.8878,-0.1258) (1.9081,-0.1138) (1.9284,-0.1023) (1.9486,-0.0913) (1.9689,-0.0809) (1.9892,-0.0710) (2.0095,-0.0618) (2.0297,-0.0531) (2.0500,-0.0451) (2.0703,-0.0377) (2.0905,-0.0309) (2.1108,-0.0247) (2.1311,-0.0191) (2.1514,-0.0141) (2.1716,-0.0097) (2.1919,-0.0059) (2.2122,-0.0026) (2.2314,-0.0000) (2.2324,0.0001) (2.2527,0.0023) (2.2730,0.0040) (2.2932,0.0052) (2.3135,0.0058) (2.3338,0.0061) (2.3541,0.0058) (2.3743,0.0052) (2.3750,0.0052) (2.3946,0.0041) (2.4149,0.0027) (2.4351,0.0008) (2.4431,-0.0000) (2.4554,-0.0014) (2.4757,-0.0039) (2.4959,-0.0068) (2.5162,-0.0100) (2.5365,-0.0134) (2.5568,-0.0172) (2.5770,-0.0212) (2.5973,-0.0255) (2.6176,-0.0300) (2.6378,-0.0347) (2.6581,-0.0396) (2.6784,-0.0447) (2.6986,-0.0500) (2.7189,-0.0555) (2.7392,-0.0611) (2.7595,-0.0669) (2.7797,-0.0728) (2.8000,-0.0789) (2.8500,-0.0943) (2.9188,-0.1163) (2.9875,-0.1392) (3.0562,-0.1625) (3.1250,-0.1862) (3.1938,-0.2099) (3.2625,-0.2335) (3.3312,-0.2569) (3.4000,-0.2801) (3.4688,-0.3028) (3.5375,-0.3251) (3.6063,-0.3469) (3.6750,-0.3681) (3.7437,-0.3887) (3.8125,-0.4087) (3.8812,-0.4281) (3.9500,-0.4469) (4.0000,-0.4601) (4.0187,-0.4650) (4.0875,-0.4825) (4.1562,-0.4994) (4.2250,-0.5157) (4.2938,-0.5313) (4.3625,-0.5463) (4.4313,-0.5607) (4.5000,-0.5745)};
      \addlegendentry{$\Delta C_K(\beta)$}
      \addplot[only marks, mark=*, mark size=2.1pt, PlotTeal] coordinates {(1.1250,3.4236) (2.3750,0.0052)};
      \addlegendentry{Certified $+$ witness}
      \addplot[only marks, mark=square*, mark size=2.0pt, PlotRed] coordinates {(1.7500,-0.2143) (4.0000,-0.4601)};
      \addlegendentry{Certified $-$ witness}
      \node[font=\scriptsize, text=PlotTeal, anchor=west] at (axis cs:1.22,3.42) {$+3.42$};
      \node[font=\scriptsize, text=PlotRed, anchor=north] at (axis cs:1.75,-0.29) {$-0.214$};
      \node[font=\scriptsize, text=PlotTeal, anchor=south] at (axis cs:2.42,0.14) {$+0.0052$};
      \node[font=\scriptsize, text=PlotRed, anchor=north] at (axis cs:4.00,-0.54) {$-0.460$};
    \end{axis}
    \begin{axis}[
      at={(fig3a.east)},
      anchor=west,
      xshift=1.65cm,
      width=0.45\textwidth,
      height=5.6cm,
      xmin=2.05, xmax=2.75,
      ymin=-72, ymax=24,
      xtick={2.1, 2.2314, 2.4431, 2.6, 2.7},
      xticklabels={$2.1$, $\beta_2$, $\beta_3$, $2.6$, $2.7$},
      ytick={-60, -40, -20, 0, 20},
      xlabel={Inverse temperature $\beta$ (zoom)},
      ylabel={$10^3\,\Delta C_K(\beta)$},
      title={\small\bfseries (b) Positive lobe around $\beta = 19/8$},
      grid=major,
      grid style={PlotSlate!15},
      tick label style={font=\scriptsize},
      label style={font=\footnotesize},
      legend style={font=\scriptsize, at={(0.04,0.06)}, anchor=south west, draw=PlotSlate!40, fill=white, inner sep=2.5pt},
    ]
      \addplot[PlotSlate!70, dotted, forget plot] coordinates {(2.05,0) (2.75,0)};
      \addplot[thick, PlotBlue, solid] coordinates {(2.0500,-45.092) (2.0583,-41.965) (2.0667,-38.942) (2.0750,-36.024) (2.0833,-33.210) (2.0917,-30.500) (2.1000,-27.893) (2.1083,-25.389) (2.1167,-22.988) (2.1250,-20.689) (2.1333,-18.492) (2.1417,-16.396) (2.1500,-14.400) (2.1583,-12.503) (2.1667,-10.706) (2.1750,-9.006) (2.1833,-7.403) (2.1917,-5.895) (2.2000,-4.483) (2.2083,-3.165) (2.2167,-1.941) (2.2250,-0.808) (2.2314,-0.000) (2.2333,0.234) (2.2417,1.186) (2.2500,2.050) (2.2583,2.826) (2.2667,3.515) (2.2750,4.119) (2.2833,4.639) (2.2917,5.077) (2.3000,5.432) (2.3083,5.707) (2.3167,5.903) (2.3250,6.020) (2.3333,6.061) (2.3417,6.026) (2.3500,5.917) (2.3583,5.734) (2.3667,5.480) (2.3750,5.154) (2.3833,4.760) (2.3917,4.297) (2.4000,3.766) (2.4083,3.170) (2.4167,2.510) (2.4250,1.786) (2.4333,0.999) (2.4417,0.152) (2.4431,-0.000) (2.4500,-0.755) (2.4583,-1.722) (2.4667,-2.745) (2.4750,-3.825) (2.4833,-4.961) (2.4917,-6.150) (2.5000,-7.392) (2.5083,-8.687) (2.5167,-10.032) (2.5250,-11.427) (2.5333,-12.870) (2.5417,-14.361) (2.5500,-15.899) (2.5583,-17.481) (2.5667,-19.109) (2.5750,-20.779) (2.5833,-22.492) (2.5917,-24.247) (2.6000,-26.041) (2.6083,-27.875) (2.6167,-29.748) (2.6250,-31.658) (2.6333,-33.604) (2.6417,-35.586) (2.6500,-37.603) (2.6583,-39.654) (2.6667,-41.737) (2.6750,-43.853) (2.6833,-45.999) (2.6917,-48.176) (2.7000,-50.383) (2.7083,-52.618) (2.7167,-54.881) (2.7250,-57.171) (2.7333,-59.487) (2.7417,-61.829) (2.7500,-64.196)};
      \addlegendentry{$10^3\,\Delta C_K(\beta)$}
      \addplot[only marks, mark=*, mark size=2.2pt, PlotTeal] coordinates {(2.3750,5.154)};
      \addlegendentry{$\beta = 19/8$ ($+5.154$)}
      \addplot[only marks, mark=o, mark size=2.1pt, thick, PlotRed] coordinates {(2.2314,0.000) (2.4431,0.000)};
      \addlegendentry{Roots $\beta_2, \beta_3$}
      \node[font=\scriptsize, text=PlotTeal, anchor=south] at (axis cs:2.375,9.5) {$+5.154 \times 10^{-3}$};
      \node[font=\scriptsize, text=PlotRed, anchor=south east] at (axis cs:2.2064,2.5) {$2.2314$};
      \node[font=\scriptsize, text=PlotRed, anchor=south west] at (axis cs:2.4681,2.5) {$2.4431$};
    \end{axis}
  \end{tikzpicture}%
}

\title{\vspace{-2.0em}\textbf{Global Sign Structure and Unbounded Parity Reversals of Primon Gases over Number Fields}}
\author{%
  Chris Heddon\thanks{Independent Researcher.}%
}
\date{December 17, 2026}

\begin{document}
\maketitle
\vspace{-2.0em}

\begin{abstract}
When a free primon gas is projected onto states of even and odd total particle number, how many times can the two parity-sector heat capacities $C_+$ and $C_-$ exchange order? We show that the answer splits sharply between the classical rational and Gaussian spectra on one side, and general number fields or gapped prime spectra on the other. For any Euler-product primon system with real prime norms $N_i > 1$, the bosonic and fermionic parity sectors differ by the common multiplicative factor $Z(2\beta)$, so all four canonical parity differences ($\Delta F, \Delta U, \Delta S, \Delta C$, even minus odd) are identical for bosons and fermions, and $\Delta C = \frac{\beta^2}{\sinh u}(\coth(u)(u')^2 - u'')$ with $u = 2\sum_i \artanh(N_i^{-\beta})$. Near a Hagedorn simple pole $(\beta - c)Z(\beta) \to \kappa > 0$ at $c > 0$, both sector capacities diverge quadratically, yet their contrast converges to the universal finite surplus $4c^2 Z(2c)/\kappa^2$; for every number field $K$, this yields $4\zeta_K(2)/\kappa_K^2$ (giving $4\zeta(2) = 2\pi^2/3$ for $\Q$ and $32G/3$ for $\Q(i)$). More generally, under Karamata regular variation of index $\alpha > 0$, $(\beta - c)^2 Z(\beta)^2 \Delta C(\beta) \to 4\alpha(2\alpha - 1)c^2 Z(2c)$ as $\beta \downarrow c$, reversing the eventual near-boundary sign across the critical index $\alpha = 1/2$. For both $\Q$ and $\Q(i)$, we establish global uniqueness of the parity reversal on $(0, 1)$, certifying $T^*_{\Q} \approx \valQTempShort$ and $T^*_{\Q(i)} \approx \valQiTempShort$ inside $10^{-42}$ rational brackets; for $\Q$, both odd-minus-even excesses $U_- - U_+$ and $S_- - S_+$ attain their unique global maxima simultaneously at $T^*_{\Q}$. Every initial rational prime truncation of length $k \ge 2$ likewise reverses uniquely over all $T > 0$, with sharp onset $k^* = 2$ ($k = 1$ gives $\Delta C \equiv 0$) and strict monotone convergence $T_k \uparrow T^*_{\Q}$. In stark contrast, uniqueness breaks down for Dedekind primon gases of real quadratic fields: $\Q(\sqrt{838})$ ($\disc = 3352$) exhibits alternating signs $+, -, +, -$ at inverse temperatures $\beta \in \{9/8, 7/4, 19/8, 4\}$, certifying at least three reversals, and for every $n \in \N$ and $a > 1$ an infinite reduced arithmetic progression of primes $p \equiv 3 \pmod 4$ produces pairwise non-isomorphic totally real quadratic fields $\Q(\sqrt{2p})$ of discriminant $8p$ with at least $n$ disjoint sign-changing intervals inside $1 < \beta < a$. Finally, arbitrarily many reversals occur for finite ordinary prime selections, and a dense set of infinite ordinary prime selections oscillates infinitely often at a genuine convergence boundary $\beta = 1$. Every theorem, proposition, lemma, and corollary is formally verified in Lean~4.34.1 with Mathlib across $89$ kernel-replayed library modules ($15{,}961$ lines; $16{,}122$ lines total including audit and regression files, $72$ public results, $2{,}725$ checked declarations, zero \texttt{sorry}s, standard axioms only).
\end{abstract}

\vspace{-1.4em}
\setcounter{tocdepth}{1}
{\small\setlength{\parskip}{0pt}\tableofcontents}
\clearpage

\section{Introduction and Summary of Main Results}\label{sec:intro}

\subsection{The parity heat-capacity reversal problem}

The rational primon gas, introduced by Julia~\cite{julia1990} and developed through the supersymmetric fermion-parity correspondence of Spector~\cite{spector1990} and the arithmetic gas factorizations of Bakas and Bowick~\cite{bakas1991} and Chair~\cite{chair2013}, assigns one free bosonic (or fermionic) mode of energy $E_p = \log p$ to each rational prime $p$. With Boltzmann's constant $k_B = 1$ and inverse temperature $\beta = 1/T > 1$, the bosonic partition function is the Riemann zeta function $Z_B(\beta) = \zeta(\beta)$ and the fermionic partition function is $Z_F(\beta) = \zeta(\beta)/\zeta(2\beta)$. Extending the mode spectrum to the nonzero prime ideals $\pp \subset \OK$ of an algebraic number field $K$ with energies $E_\pp = \log N(\pp)$ yields the Dedekind primon gas $Z_K(\beta) = \zeta_K(\beta)$~\cite{bost1995,cohen1999,alkan2026}, while replacing primes by an arbitrary family of real norms $N_i > 1$ yields the Beurling primon gas~\cite{julia1994,hilberdink2006}.

In canonical statistical mechanics with fixed total particle-number parity (used in finite-grain superconductivity by Tuominen et al.~\cite{tuominen1992} and developed self-consistently by Jank\'o, Smith, and Ambegaokar~\cite{janko1994}), one projects any free multi-mode system onto states of even and odd total particle number. For the rational primon gas, the bosonic even and odd partition functions sum $n^{-\beta}$ over positive integers $n$ according to the sign of Liouville's function $\lambda(n) = (-1)^{\Omega(n)}$, whereas the fermionic sectors restrict to squarefree integers weighted by the M\"obius function $\mu(n)$ (\cref{prop:arithmetic-sectors}). At low temperature ($T \to 0$, $\beta \to \infty$), the odd sector carries a higher heat capacity than the even sector ($C_- > C_+$) because its ground state lies above the vacuum and sits closer to a denser band of low-lying excitations. Near the Hagedorn boundary $T \uparrow 1$ ($\beta \downarrow 1$), however, both sector heat capacities diverge as $(1 - T)^{-2}$, while the even sector pulls ahead by a finite amount ($C_+ - C_- \to 4\zeta(2) = 2\pi^2/3 > 0$, \cref{thm:rational-boundary}). Consequently, the heat-capacity contrast $\Delta C(T) := C_+(T) - C_-(T)$ must change sign at least once on $(0, 1)$.

This paper resolves the global sign structure of $\Delta C$ across rational, truncated, number-field, and Beurling prime spectra:
\begin{quote}
\emph{How often can the even and odd parity-sector heat capacities exchange order?}
\end{quote}
The answer exhibits a striking dichotomy between contiguous spectra and gapped or arithmetically structured spectra:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item \emph{Strict uniqueness for $\Q$, $\Q(i)$, and all rational prefixes.} Both the rational primon gas ($\Q$) and the Gaussian primon gas ($\Q(i)$) reverse parity heat-capacity order \emph{exactly once} on $(0, 1)$, at certified temperatures $T^*_{\Q} \approx \valQTempShort$ and $T^*_{\Q(i)} \approx \valQiTempShort$ (\cref{thm:rational-critical,thm:gaussian-reversal}). Every finite initial segment of $k \ge 2$ rational primes likewise reverses uniquely over the entire positive temperature axis $T > 0$, with sharp onset $k^* = 2$ ($k = 1$ gives $\Delta C \equiv 0$) and strict monotone convergence $T_k \uparrow T^*_{\Q}$ (\cref{thm:truncation-reversal,thm:sharp-onset,thm:strict-convergence}).
  \item \emph{Breakdown of uniqueness and unbounded reversals in quadratic fields and prime selections.} Uniqueness fails already for totally real quadratic fields. The genuine Dedekind primon gas of $\Q(\sqrt{838})$ ($\disc = 3352$) changes sign at least three times across $\beta \in [9/8, 4]$ (\cref{thm:real838-signs,thm:real838-multi}). More dramatically, for every integer $n \ge 1$ and every inverse-temperature cutoff $a > 1$, there is an infinite reduced arithmetic progression of primes $p \equiv 3 \pmod 4$ such that every totally real quadratic field $\Q(\sqrt{2p})$ (discriminant $8p$, pairwise non-isomorphic) exhibits at least $n$ disjoint sign-changing intervals inside $1 < \beta < a$ (\cref{thm:quadratic-progression}). The same unbounded oscillation holds for finite selections of ordinary primes (\cref{thm:unbounded-finite}), while a dense set of infinite ordinary prime selections oscillates infinitely often at a genuine convergence boundary $\beta = 1$ (\cref{thm:recurrent-selections}).
\end{itemize}
All theorems hold identically for bosons and fermions (\cref{thm:parity-invariance}), require no assumption on zeros of zeta or $L$-functions, and are formally verified in Lean~4.34.1 with Mathlib~\cite{demoura2021,mathlib2020} in the package \texttt{PrimonParity}.

\subsection{Summary of main results}

\cref{tab:main-results} summarizes the main theorems established in Sections~\ref{sec:euler}--\ref{sec:multi} and records their corresponding declarations in the Lean~4 library \texttt{PrimonParity}.

\begin{table}[t]
  \centering
  \caption{Summary of main results and their verified Lean~4.34.1 declarations in \texttt{PrimonParity}. Every statement applies identically to bosonic and fermionic statistics under $k_B = 1$, $T = 1/\beta$, and $\Delta C = C_+ - C_-$.}
  \label{tab:main-results}
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.3cm}>{\raggedright\arraybackslash}p{7.1cm}>{\raggedright\arraybackslash}p{5.5cm}@{}}
    \toprule
    Result & Mathematical content & Lean declaration (\texttt{PrimonParity.}) \\
    \midrule
    \cref{prop:arithmetic-sectors,prop:factorization,thm:parity-invariance} & Liouville/M\"obius state sums; common $Z(2\beta)$ sector factor; exact boson-fermion equality of $\Delta F, \Delta U, \Delta S, \Delta C$ & \LeanSym{arithmetic\_sectors}, \LeanSym{PrimeSystem.factorization}, \LeanSym{PrimeSystem.invariance} \\
    \cref{prop:artanh-sum,lem:universal-criterion} & Odd-power potential $u = 2\sum \artanh(N_i^{-\beta})$; universal criterion $\Delta C = \frac{\beta^2}{\sinh u}(\coth(u)(u')^2 - u'')$ & \LeanSym{PrimeSystem.artanh\_sum}, \LeanSym{universal\_criterion} \\
    \cref{thm:rational-boundary,thm:hagedorn-surplus,thm:ideal-surplus} & Hagedorn simple-pole surplus $\Delta C \to 4c^2 Z(2c)/\kappa^2$; for every number field $K$, $\Delta C_K \to 4\zeta_K(2)/\kappa_K^2$ ($2\pi^2/3$ for $\Q$) & \LeanSym{rational\_boundary}, \LeanSym{PrimeSystem.hagedorn\_surplus}, \LeanSym{ideal\_surplus} \\
    \cref{thm:regular-surplus,cor:regular-sign} & Regular-variation law $(\beta-c)^2 Z^2 \Delta C \to 4\alpha(2\alpha-1)c^2 Z(2c)$ as $\beta \downarrow c$; eventual sign flips at $\alpha = 1/2$ & \LeanSym{PrimeSystem.regular\_surplus}, \LeanSym{PrimeSystem.regular\_sign} \\
    \cref{lem:first-law,thm:rational-critical,thm:gaussian-reversal} & Global uniqueness on $(0, 1)$ for $\Q$ ($T^* \approx \valQTempShort$) and $\Q(i)$ ($T^* \approx \valQiTempShort$) to $10^{-42}$; simultaneous strict peaks of $U_- - U_+$ and $S_- - S_+$ & \LeanSym{first\_law}, \LeanSym{rational\_critical\_point}, \LeanSym{gaussian\_field\_reversal} \\
    \cref{thm:truncation-reversal,thm:sharp-onset,thm:strict-convergence} & Sharp onset $k^* = 2$ ($k = 1$ gives $\Delta C \equiv 0$); unique reversal on all $T > 0$ for every prefix $k \ge 2$; $1/4 < T_k < 1$ and $T_k \uparrow T^*_{\Q}$ strictly & \LeanSym{truncation\_reversal}, \LeanSym{sharp\_onset}, \LeanSym{Prefix.strict\_convergence} \\
    \cref{thm:finite-reversal,thm:multi-reversal} & Existence for every finite spectrum with $\ge 2$ modes and unique lightest mode; $\ge 3$ reversals for norms $\{2, 4, 256^{\times 10}\}$ & \LeanSym{PrimeSystem.finite\_reversal}, \LeanSym{multi\_reversal} \\
    \cref{thm:real838-signs,thm:real838-multi} & Alternating signs $+, -, +, -$ at $\beta \in \{9/8, 7/4, 19/8, 4\}$ giving $\ge 3$ reversals for the Dedekind gas of $\Q(\sqrt{838})$ ($\disc = 3352$) & \LeanSym{real838\_signs}, \LeanSym{real\_field\_multi\_reversal} \\
    \cref{thm:quadratic-progression} & For every $n \in \N$, $a > 1$, a reduced progression of primes $p \equiv 3 \pmod 4$ gives fields $\Q(\sqrt{2p})$ ($\disc = 8p$) with $\ge n$ reversals in $1 < \beta < a$ & \LeanSym{quadratic\_progression} \\
    \cref{thm:unbounded-finite,thm:recurrent-selections} & Unbounded reversals for finite ordinary prime selections; dense set of infinite selections with infinitely many zeros accumulating at $\beta = 1$ & \LeanSym{unbounded\_finite\_reversals}, \LeanSym{recurrent\_selections} \\
    \bottomrule
  \end{tabular}
\end{table}

\section{General Euler-Product Primon Systems and Parity Invariance}\label{sec:euler}

\subsection{Prime systems, projected sectors, and canonical observables}

We work in the Beurling-type generality of~\cite{julia1994,hilberdink2006}, allowing repeated norms so that prime ideal spectra of number fields and finite multi-degenerate toy models enter on the exact same footing.

\begin{definition}[Prime system, \LeanSym{PrimeSystem}]\label{def:prime-system}
A \emph{prime system} $P = (\iota, N, c)$ consists of an index type $\iota$, a real threshold $c \ge 0$, and a norm map $N : \iota \to \R$ satisfying $N_i > 1$ for every $i \in \iota$ together with summability $\sum_{i \in \iota} N_i^{-\beta} < \infty$ for every $\beta > c$. Distinct indices may share the same norm.
\end{definition}

Set $E_i := \log N_i > 0$ and $q_i(\beta) := N_i^{-\beta} = e^{-\beta E_i} \in (0, 1)$ for $\beta > c$. Summability of $q_i(\beta)$ is equivalent to convergence of the bosonic Euler product to a finite positive limit (\LeanSym{PrimeSystem.ofProduct}), yielding the unprojected bosonic and fermionic partition functions
\begin{equation}\label{eq:zb-zf}
  Z_B(\beta) = Z(\beta) := \prod_{i \in \iota} \bigl(1 - q_i(\beta)\bigr)^{-1},
  \qquad
  Z_F(\beta) := \prod_{i \in \iota} \bigl(1 + q_i(\beta)\bigr) = \frac{Z(\beta)}{Z(2\beta)}
\end{equation}
for every $\beta > c$ (\LeanSym{PrimeSystem.boson\_product}, \LeanSym{PrimeSystem.fermion\_product}).

The parity operator $(-1)^{N}$ acts mode by mode, replacing $q_i$ by $-q_i$ in each factor~\cite{spector1990,bakas1991,chair2013}. For bosons, the signed trace is $\prod_i (1 + q_i)^{-1} = Z(2\beta)/Z(\beta)$; for fermions, the signed trace is $\prod_i (1 - q_i) = 1/Z(\beta)$. Dividing each signed trace by its unsigned partition function produces the \emph{same} mean parity (order parameter) for both statistics:
\begin{equation}\label{eq:order-param}
  m(\beta) := \frac{Z(2\beta)}{Z(\beta)^2} = \prod_{i \in \iota} \frac{1 - q_i(\beta)}{1 + q_i(\beta)} \in (0, 1)
\end{equation}
whenever $\iota$ is nonempty (\LeanSym{orderParam}, \LeanSym{PrimeSystem.mean\_product}). Following the fixed-number-parity projection of Tuominen et al.~\cite{tuominen1992} and Jank\'o, Smith, and Ambegaokar~\cite{janko1994}, the even ($+$) and odd ($-$) parity-sector partition functions for statistics $a \in \{\mathrm{B}, \mathrm{F}\}$ are
\begin{equation}\label{eq:sectors}
  Z_\pm^{(a)}(\beta) := \frac{Z_a(\beta)}{2}\bigl(1 \pm m(\beta)\bigr).
\end{equation}

For any positive twice-differentiable partition function $Y(\beta)$ with $\ell(\beta) := \log Y(\beta)$, we adopt units $k_B = 1$, $T = 1/\beta$, and define the canonical free energy, internal energy, entropy, and heat capacity by
\begin{equation}\label{eq:observables}
  F_Y(\beta) := -\frac{\ell(\beta)}{\beta}, \qquad
  U_Y(\beta) := -\ell'(\beta), \qquad
  S_Y(\beta) := \ell(\beta) + \beta U_Y(\beta), \qquad
  C_Y(\beta) := \beta^2 \ell''(\beta),
\end{equation}
where primes denote differentiation with respect to inverse temperature $\beta$. Evaluating at temperature $T > 0$ writes $O(T) := O(1/T)$ (\LeanSym{atTemp}). Throughout the paper, every parity difference subtracts odd from even:
\begin{equation}\label{eq:deltas}
  \Delta F := F_+ - F_-, \qquad
  \Delta U := U_+ - U_-, \qquad
  \Delta S := S_+ - S_-, \qquad
  \Delta C := C_+ - C_-.
\end{equation}
Conversely, when discussing the first-law peaks in \cref{sec:uniqueness}, the \emph{excess} observables take odd minus even: $U_- - U_+ = -\Delta U$ and $S_- - S_+ = -\Delta S$.

\subsection{Arithmetic state sums and Dedekind primon gases}

For the rational primes ($\iota = \text{primes}$, $N_p = p$, $c = 1$), $Z(\beta) = \zeta(\beta)$~\cite{julia1990,schumayer2011}. Every microstate of the bosonic gas corresponds to a positive integer $n = \prod p^{e_p}$ of energy $\log n$ and parity sign $\lambda(n) = (-1)^{\sum e_p}$ (Liouville's function), while every fermionic microstate corresponds to a squarefree positive integer with sign $\mu(n) = \lambda(n)$~\cite{spector1990}.

\begin{proposition}[Arithmetic parity-sector state sums, \LeanSym{arithmetic\_sectors}]\label{prop:arithmetic-sectors}
For every inverse temperature $\beta > 1$ and both statistics $a \in \{\mathrm{B}, \mathrm{F}\}$, the even and odd rational parity-sector partition functions equal the absolutely convergent Dirichlet series over allowed microstates of fixed parity:
\begin{align*}
  Z_\pm^{(\mathrm{B})}(\beta)
  &= \sum_{\substack{n \ge 1 \\ \lambda(n) = \pm 1}} n^{-\beta}
   = \frac{1}{2}\!\left(\zeta(\beta) \pm \frac{\zeta(2\beta)}{\zeta(\beta)}\right), \\
  Z_\pm^{(\mathrm{F})}(\beta)
  &= \sum_{\substack{n \ge 1,\; \mu^2(n) = 1 \\ \mu(n) = \pm 1}} n^{-\beta}
   = \frac{1}{2}\!\left(\frac{\zeta(\beta)}{\zeta(2\beta)} \pm \frac{1}{\zeta(\beta)}\right).
\end{align*}
\end{proposition}

\begin{proof}[Proof outline]
For $\beta > 1$, complete multiplicativity of $\lambda(n) n^{-\beta}$ and multiplicativity of $\mu(n)^j n^{-\beta}$ ($j \in \{1, 2\}$) yield the Euler products $\sum_{n \ge 1} \lambda(n) n^{-\beta} = \zeta(2\beta)/\zeta(\beta)$, $\sum_{n \ge 1} \mu(n)^2 n^{-\beta} = \zeta(\beta)/\zeta(2\beta)$, and $\sum_{n \ge 1} \mu(n) n^{-\beta} = 1/\zeta(\beta)$ (\LeanSym{liouville\_sum}, \LeanSym{squarefree\_sum}, \LeanSym{moebius\_sum}). Taking half-sums and half-differences with $\sum_{n \ge 1} n^{-\beta} = \zeta(\beta)$ projects onto $\lambda(n) = \pm 1$ and squarefree $\mu(n) = \pm 1$.
\end{proof}

More generally, for any number field $K$, the nonzero prime ideals $\pp \subset \OK$ with absolute norms $N(\pp) = [\OK : \pp] > 1$ form a prime system \LeanSym{idealPrimes K} with $c = 1$, whose bosonic partition function equals the real Dedekind zeta function $\zeta_K(\beta) = \sum_{I \subset \OK} N(I)^{-\beta}$ on $\beta > 1$ (\LeanSym{dedekind\_product}, \LeanSym{dedekind\_complex}). While $\zeta_K(\beta)$ has long appeared as a KMS partition function in operator-algebraic statistical mechanics~\cite{bost1995,cohen1999,connes2005,cornelissen2010} and more recently as an unprojected number-field primon gas in the Nicolas-type truncation study of Alkan~\cite{alkan2026}, none of those works introduces parity-projected sectors $Z_\pm$ or studies the heat-capacity contrast $\Delta C$.

\subsection{Boson-fermion invariance and the universal curvature criterion}

Because the unprojected partitions satisfy $Z_B(\beta) = Z(2\beta) Z_F(\beta)$ while the mean parity $m(\beta)$ is shared by both statistics, the doubled-temperature partition function $Z(2\beta)$ factors identically out of both parity sectors.

\begin{proposition}[Sector factorization, \LeanSym{PrimeSystem.factorization}]\label{prop:factorization}
For every prime system $P = (\iota, N, c)$ and every $\beta > c$,
\[
  Z_+^{(\mathrm{B})}(\beta) = Z(2\beta)\, Z_+^{(\mathrm{F})}(\beta)
  \qquad\text{and}\qquad
  Z_-^{(\mathrm{B})}(\beta) = Z(2\beta)\, Z_-^{(\mathrm{F})}(\beta).
\]
\end{proposition}

\begin{theorem}[Canonical boson-fermion parity invariance, \LeanSym{PrimeSystem.invariance}]\label{thm:parity-invariance}
Let $P = (\iota, N, c)$ be a nonempty prime system. For every $\beta > c$, all four canonical parity differences coincide identically for bosons and fermions:
\[
  \Delta F_B(\beta) = \Delta F_F(\beta), \quad
  \Delta U_B(\beta) = \Delta U_F(\beta), \quad
  \Delta S_B(\beta) = \Delta S_F(\beta), \quad
  \Delta C_B(\beta) = \Delta C_F(\beta).
\]
\end{theorem}

\begin{proof}
By \cref{prop:factorization}, $\log Z_+^{(a)}(\beta) - \log Z_-^{(a)}(\beta)$ cancels the common prefactor $\log(Z_a(\beta)/2)$ and equals the statistics-independent contrast
\begin{equation}\label{eq:log-ratio}
  L(\beta) := \log\!\left(\frac{Z_+^{(a)}(\beta)}{Z_-^{(a)}(\beta)}\right) = \log\!\left(\frac{1 + m(\beta)}{1 - m(\beta)}\right) = 2\artanh\!\bigl(m(\beta)\bigr).
\end{equation}
Since $P$ is nonempty and $\beta > c$, termwise Laplace differentiation (\LeanSym{PrimeSystem.shape}) implies $Z$ is twice differentiable at $\beta$ and $2\beta$ with $0 < m(\beta) < 1$ (\LeanSym{PrimeSystem.regular}). Hence $L$ and its first two derivatives are independent of $a \in \{\mathrm{B}, \mathrm{F}\}$, and \eqref{eq:observables} gives equality of $\Delta F, \Delta U, \Delta S$, and $\Delta C$.
\end{proof}

Define the positive \emph{parity potential} $u(\beta) := -\log m(\beta) = \log\bigl(Z(\beta)^2 / Z(2\beta)\bigr) > 0$. Expanding the mode product \eqref{eq:order-param} immediately isolates the odd prime powers.

\begin{proposition}[Odd-power Laplace representation, \LeanSym{PrimeSystem.artanh\_sum}]\label{prop:artanh-sum}
For every prime system $P = (\iota, N, c)$ and every $\beta > c$,
\begin{equation}\label{eq:artanh-sum}
  u(\beta) = -\log m(\beta) = 2 \sum_{i \in \iota} \artanh\!\bigl(N_i^{-\beta}\bigr)
  = \sum_{i \in \iota} \sum_{k=0}^{\infty} \frac{2}{2k + 1}\, e^{-\beta (2k+1) E_i}.
\end{equation}
In particular, $u$ is completely monotone on $(c, \infty)$: writing $V(\beta) := -u'(\beta)$, $W(\beta) := u''(\beta)$, and $R(\beta) := -u'''(\beta)$, each odd-power moment is a strictly positive Laplace series whenever $\iota$ is nonempty (\LeanSym{PrimeSystem.potential\_eq}, \LeanSym{Spectrum.deriv\_moment}).
\end{proposition}

Equation~\eqref{eq:log-ratio}, which follows directly from the parity-projected partition functions of Tuominen et al.~\cite{tuominen1992} and Jank\'o, Smith, and Ambegaokar~\cite[Eqs.~(1.1)--(1.2)]{janko1994}, rewrites in terms of $u$ as $L(\beta) = 2\artanh(e^{-u(\beta)}) = \log\coth(u(\beta)/2)$ (\LeanSym{logRatio\_coth}). Differentiating twice yields the universal curvature criterion that governs all subsequent sign analyses.

\begin{lemma}[Universal parity heat-capacity criterion, \LeanSym{universal\_criterion}]\label{lem:universal-criterion}
Let $Z : \R \to \R$ satisfy the local regularity conditions at $\beta > 0$ ($Z(\beta) > 0$, $Z(2\beta) > 0$, $0 < m(\beta) < 1$, and $Z$ twice differentiable at $\beta$ and $2\beta$). Then for both statistics $a \in \{\mathrm{B}, \mathrm{F}\}$,
\begin{equation}\label{eq:universal-criterion}
  \Delta C(\beta) = \beta^2 L''(\beta) = \frac{\beta^2}{\sinh u(\beta)}\Bigl(\coth\bigl(u(\beta)\bigr)\, u'(\beta)^2 - u''(\beta)\Bigr).
\end{equation}
Equivalently, in terms of $m = e^{-u}$, $V = -u'$, and $W = u''$,
\begin{equation}\label{eq:indicator-form}
  \Delta C(\beta) = \frac{2\beta^2 m(\beta)}{\bigl(1 - m(\beta)^2\bigr)^2}\, I(\beta),
  \qquad
  I(\beta) := \bigl(1 + m(\beta)^2\bigr) V(\beta)^2 - \bigl(1 - m(\beta)^2\bigr) W(\beta),
\end{equation}
and also $\Delta C(\beta) = 2\beta^2 \bigl[m''(1 - m^2) + 2m(m')^2\bigr]/(1 - m^2)^2$. In particular, for $\beta > 0$, $\sgn(\Delta C(\beta)) = \sgn\bigl(\coth(u)(u')^2 - u''\bigr) = \sgn(I(\beta))$.
\end{lemma}

\begin{proof}
Since $m = e^{-u} \in (0, 1)$, we have $\sinh u = (1 - m^2)/(2m) > 0$ and $\coth u = (1 + m^2)/(1 - m^2)$. Direct differentiation of $L = \log\coth(u/2)$ gives $L' = -u'/\sinh u$ and
\[
  L'' = \frac{-u'' \sinh u + (u')^2 \cosh u}{\sinh^2 u}
      = \frac{1}{\sinh u}\bigl(\coth(u)\,(u')^2 - u''\bigr).
\]
Multiplying by $\beta^2$ gives \eqref{eq:universal-criterion}, and substituting $\sinh u$ and $\coth u$ in terms of $m$ yields \eqref{eq:indicator-form}.
\end{proof}

\begin{remark}[Historical context on the reciprocal zeta function]\label{rem:historical-zeta}
For the rational fermionic gas, Spector~\cite{spector1990} noted that the signed trace $\sum_{n \ge 1} \mu(n) n^{-\beta} = 1/\zeta(\beta)$ links fermionic parity directly to the M\"obius function. Holomorphy and convergence properties of $1/\zeta(s)$ on $\operatorname{Re}(s) > 1/2$ are classically tied to the location of nontrivial zeta zeros (Littlewood's 1912 theorem; see Titchmarsh~\cite[Section~14.25]{titchmarsh1986}). We record this strictly as historical context: every theorem in the present paper operates on the real convergence half-line $\beta > c$ and makes no hypothesis about zeros of $\zeta(s)$ or $\zeta_K(s)$.
\end{remark}

\section{Exact Hagedorn Surplus and Regular-Variation Scaling Law}\label{sec:surplus}

As temperature approaches the Hagedorn threshold $T \uparrow T_c = 1/c$ ($\beta \downarrow c$), the partition function $Z(\beta)$ diverges, forcing $m(\beta) = Z(2\beta)/Z(\beta)^2 \to 0$. At first glance, differentiating $\log Z_\pm = \log(Z_a/2) + \log(1 \pm m)$ might appear to require subleading analytic data beyond the leading pole of $Z$. Remarkably, complete monotonicity of $\log Z$ allows differentiation of the leading asymptotic without meromorphic continuation, and passing to $m = Z(2\beta)/Z(\beta)^2$ cancels all subleading divergences.

\subsection{Simple poles and the universal number-field surplus}

For the rational gas, both parity-sector heat capacities blow up quadratically at $T = 1$, yet their difference stabilizes at the Basel constant $4\zeta(2) = 2\pi^2/3$.

\begin{theorem}[Rational Hagedorn boundary and Basel surplus, \LeanSym{rational\_boundary}]\label{thm:rational-boundary}
For both statistics $a \in \{\mathrm{B}, \mathrm{F}\}$, let $C_+^{(a)}(T)$ and $C_-^{(a)}(T)$ be the parity-sector heat capacities of the rational primon gas on $T \in (0, 1)$. As $T \uparrow 1$,
\[
  C_\pm^{(a)}(T) \longrightarrow +\infty,
  \qquad
  (1 - T)^2 C_\pm^{(a)}(T) \longrightarrow 1,
\]
whereas their even-minus-odd difference converges to the finite positive limit
\[
  \lim_{T \uparrow 1} \bigl(C_+^{(a)}(T) - C_-^{(a)}(T)\bigr) = 4\zeta(2) = \frac{2\pi^2}{3} \approx \valBaselFour.
\]
\end{theorem}

\cref{thm:rational-boundary} is a special case ($c = 1$, $\kappa = 1$) of a universal law holding for every Beurling prime system with a simple pole at $c > 0$.

\begin{theorem}[Universal Hagedorn simple-pole surplus, \LeanSym{PrimeSystem.hagedorn\_surplus}]\label{thm:hagedorn-surplus}
Let $P = (\iota, N, c)$ be a prime system with $c > 0$, and suppose $Z$ has a simple-pole leading equivalent $(\beta - c) Z(\beta) \to \kappa$ as $\beta \downarrow c$ for some $\kappa > 0$. Then for both statistics $a \in \{\mathrm{B}, \mathrm{F}\}$,
\begin{equation}\label{eq:hagedorn-surplus}
  \lim_{\beta \downarrow c} \Delta C(\beta) = \frac{4 c^2 Z(2c)}{\kappa^2}.
\end{equation}
\end{theorem}

\begin{proof}[Proof outline]
Because $\log Z(\beta) = \sum_{i, k \ge 1} k^{-1} e^{-\beta k E_i}$ is completely monotone on $(c, \infty)$, $Z = \exp(\log Z)$ satisfies $Z > 0$, $Z'$ increasing, and $Z''$ decreasing on $(c, \infty)$ (\LeanSym{PoleShape}). For $\delta = \beta - c > 0$ and any $r > 0$, comparing the secant slope between $c + \delta$ and $c + r\delta$ against $Z'$ from either side and letting $r \to 1$ upgrades $\delta Z(c + \delta) \to \kappa$ to $\delta^2 Z'(c + \delta) \to -\kappa$ and $\delta^3 Z''(c + \delta) \to 2\kappa$ without assuming analytic continuation (\LeanSym{Pole.lean}). Setting $Y(\beta) := 1/Z(\beta)$ then yields $Y \to 0$, $Y' = -Z'/Z^2 \to 1/\kappa$, and
\[
  Y Y'' = \frac{2(Z')^2 - Z Z''}{Z^4} = \frac{2(\delta^2 Z')^2 - (\delta Z)(\delta^3 Z'')}{(\delta Z)^4} \longrightarrow \frac{2(-\kappa)^2 - \kappa(2\kappa)}{\kappa^4} = 0.
\]
Thus $Y^2$ has right-hand jet $(0, 0, 2/\kappa^2)$ at $c$. Since $2c > c$ lies inside the convergence domain, $Z(2\beta)$ is smooth at $c$, so $m(\beta) = Z(2\beta) Y(\beta)^2$ has right-hand jet $(0, 0, 2Z(2c)/\kappa^2)$ (\LeanSym{Critical.mass\_boundary}). Substituting this jet into $\Delta C = 2\beta^2 [m''(1 - m^2) + 2m(m')^2]/(1 - m^2)^2$ yields $2c^2 \cdot 2Z(2c)/\kappa^2 = 4c^2 Z(2c)/\kappa^2$. Note that $\kappa > 0$ forces $\iota$ to be nonempty automatically.
\end{proof}

Applying \cref{thm:hagedorn-surplus} to the genuine integral-ideal Dedekind zeta function of an arbitrary algebraic number field $K$ (with $c = 1$ and positive residue $\kappa_K = \operatorname{Res}_{s=1} \zeta_K(s)$ from the analytic class number formula in Mathlib) gives the exact number-field surplus law.

\begin{theorem}[Dedekind ideal Hagedorn surplus, \LeanSym{ideal\_surplus}]\label{thm:ideal-surplus}
For every algebraic number field $K$ and both statistics $a \in \{\mathrm{B}, \mathrm{F}\}$, the parity-sector heat-capacity contrast of the Dedekind primon gas $\zeta_K$ satisfies
\begin{equation}\label{eq:ideal-surplus}
  \lim_{\beta \downarrow 1} \Delta C_K(\beta) = \frac{4 \zeta_K(2)}{\kappa_K^2},
\end{equation}
where $\kappa_K > 0$ is the residue of $\zeta_K(s)$ at $s = 1$.
\end{theorem}

For $K = \Q$, $\kappa_{\Q} = 1$ and \eqref{eq:ideal-surplus} recovers $4\zeta(2) = 2\pi^2/3 \approx \valBaselFour$. For the Gaussian field $K = \Q(i)$, $\zeta_{\Q(i)}(s) = \zeta(s) L(s, \chi_{-4})$, $\kappa_{\Q(i)} = L(1, \chi_{-4}) = \pi/4$, and $L(2, \chi_{-4}) = G \approx \valCatalanSix$ (Catalan's constant), so \eqref{eq:ideal-surplus} simplifies in closed form to
\[
  \lim_{\beta \downarrow 1} \Delta C_{\Q(i)}(\beta)
  = \frac{4 \cdot (\pi^2/6) G}{(\pi/4)^2}
  = \frac{32 G}{3} \approx \valQiSurplusFour.
\]
For the real quadratic field $K = \Q(\sqrt{838})$ studied in \cref{sec:multi}, $L(1, \chi_{3352}) \approx \valRealEightThreeEightLOne$ and the boundary surplus is $4\zeta_K(2)/\kappa_K^2 \approx \valRealEightThreeEightSurplus$.

\subsection{Regular-variation scaling and the critical index \texorpdfstring{$\alpha = 1/2$}{alpha = 1/2}}

For Beurling prime spectra or infinite subsets of rational primes, $Z(\beta)$ need not have a simple pole at its convergence boundary $c > 0$; it can diverge like $(\beta - c)^{-\alpha} \ell(\beta - c)$ for any growth index $\alpha > 0$ and slowly varying factor $\ell$~\cite{bingham1987}. Write \LeanSym{RegularGrowth Z c $\alpha$} for the Karamata ratio hypothesis
\begin{equation}\label{eq:regular-growth}
  \lim_{\beta \downarrow c} \frac{Z\bigl(c + r(\beta - c)\bigr)}{Z(\beta)} = r^{-\alpha}
  \qquad \text{for every } r > 0.
\end{equation}

\begin{theorem}[Regular-variation scaling law, \LeanSym{PrimeSystem.regular\_surplus}]\label{thm:regular-surplus}
Let $P = (\iota, N, c)$ be a nonempty prime system with $c > 0$. Suppose $Z$ satisfies \eqref{eq:regular-growth} with index $\alpha > 0$. Then for both statistics $a \in \{\mathrm{B}, \mathrm{F}\}$, as $\beta \downarrow c$,
\begin{equation}\label{eq:regular-surplus}
  (\beta - c)^2 Z(\beta)^2 \Delta C(\beta) \longrightarrow 4\alpha(2\alpha - 1)\, c^2 Z(2c).
\end{equation}
Both individual sector heat capacities preserve the leading index $\alpha$, satisfying $(\beta - c)^2 (\log Z_\pm^{(a)})''(\beta) \to \alpha$ (\LeanSym{PrimeSystem.\allowbreak regular\_\allowbreak sectors}). If in particular $(\beta - c)^\alpha Z(\beta) \to K > 0$ as $\beta \downarrow c$, then
\[
  (\beta - c)^{2 - 2\alpha} \Delta C(\beta) \longrightarrow \frac{4\alpha(2\alpha - 1)\, c^2 Z(2c)}{K^2}
\]
(\LeanSym{PrimeSystem.power\_surplus}).
\end{theorem}

\begin{corollary}[Critical index $\alpha = 1/2$ sign law, \LeanSym{PrimeSystem.regular\_sign}]\label{cor:regular-sign}
Under the hypotheses of \cref{thm:regular-surplus}, if $\alpha \ne 1/2$, then there exists $\varepsilon > 0$ such that for all $\beta \in (c, c + \varepsilon)$ and both statistics $a \in \{\mathrm{B}, \mathrm{F}\}$,
\[
  \sgn\bigl(\Delta C(\beta)\bigr) = \sgn(2\alpha - 1).
\]
Thus $\Delta C(\beta) > 0$ near $c^+$ whenever $\alpha > 1/2$, and $\Delta C(\beta) < 0$ near $c^+$ whenever $0 < \alpha < 1/2$.
\end{corollary}

\begin{proof}[Proof outline of \cref{thm:regular-surplus} and \cref{cor:regular-sign}]
Applying the monotone-derivative secant lemma (\LeanSym{RegularGrowth.derivative\_limit}) twice to $r \mapsto Z(c + r(\beta - c))/Z(\beta)$ yields $(\beta - c) Z'(\beta)/Z(\beta) \to -\alpha$ and $(\beta - c)^2 Z''(\beta)/Z(\beta) \to \alpha(\alpha + 1)$ (\LeanSym{RegularGrowth.normalized}). Hence the log-partition derivatives satisfy $(\beta - c)(\log Z)'(\beta) \to -\alpha$ and $(\beta - c)^2(\log Z)''(\beta) \to \alpha$. Since $2c > c$, the terms from $\log Z(2\beta)$ are $O(1)$ and vanish after multiplying by $(\beta - c)$ or $(\beta - c)^2$, giving $(\beta - c) u'(\beta) \to -2\alpha$ and $(\beta - c)^2 u''(\beta) \to 2\alpha$ (\LeanSym{PrimeSystem.potential\_limits}). Because $\alpha > 0$ forces $Z(\beta) \to \infty$, we have $m(\beta) = Z(2\beta)/Z(\beta)^2 \to 0$. Substituting into the exact identity (\LeanSym{PrimeSystem.scaled\_identity})
\[
  (\beta - c)^2 Z(\beta)^2 \Delta C(\beta)
  = \frac{2\beta^2 Z(2\beta)}{1 - m^2}
    \left(\frac{1 + m^2}{1 - m^2}\bigl((\beta - c) u'(\beta)\bigr)^2 - (\beta - c)^2 u''(\beta)\right)
\]
gives $2 c^2 Z(2c) \bigl((-2\alpha)^2 - 2\alpha\bigr) = 4\alpha(2\alpha - 1) c^2 Z(2c)$. Since $(\beta - c)^2 Z(\beta)^2 > 0$ and $c^2 Z(2c) > 0$, \cref{cor:regular-sign} follows immediately whenever $\alpha \ne 1/2$.
\end{proof}

\begin{remark}[Coordinate scaling and the boundary rate $\alpha = 1/2$]\label{rem:regular-scope}
Two points deserve explicit emphasis:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
  \item \emph{Inverse-temperature versus temperature scaling.} \cref{thm:regular-surplus} is stated strictly as $\beta \downarrow c$. When rewritten in temperature $T = 1/\beta \uparrow T_c := 1/c$, the Jacobian $\beta - c = c(T_c - T)/T \sim c^2 (T_c - T)$ introduces a factor $c^{-4}$, yielding
  \[
    (T_c - T)^2 Z(1/T)^2 \Delta C(1/T) \longrightarrow 4\alpha(2\alpha - 1)\, c^{-2} Z(2c)
    \qquad (T \uparrow T_c).
  \]
  At $c = 1$ (such as all number-field spectra), $c^2 = c^{-2} = 1$.
  \item \emph{Vanishing leading coefficient at $\alpha = 1/2$.} When $\alpha = 1/2$, the coefficient $4\alpha(2\alpha - 1)$ vanishes and \cref{thm:regular-surplus} makes no eventual sign assertion. For example, primes $p \equiv 1 \pmod 4$ have Dirichlet density $1/2$ ($\alpha = 1/2$), where numerical evaluation indicates a small negative scaled value near $\beta = 1^+$. Conversely, if a prime system at $c = 1$ satisfies \LeanSym{RegularGrowth} with index $\alpha > 0$ and oscillates infinitely often in every right neighborhood of $1$ (\LeanSym{ReentersAtOne}), then \cref{cor:regular-sign} forces $\alpha = 1/2$ (\LeanSym{PrimeSystem.growth\_of\_reentrance}).
\end{enumerate}
\end{remark}

\begin{table}[t]
  \centering
  \caption{Regular-variation leading coefficients $4\alpha(2\alpha - 1)$ of \cref{thm:regular-surplus,cor:regular-sign} across growth indices $\alpha = d/4$, showing the exact sign change across $\alpha = 1/2$ and recovery of the simple-pole law at $\alpha = 1$.}
  \label{tab:regular-variation}
  \small
  \PaperTableRegularVariation
\end{table}

\section{Unique Reversal for \texorpdfstring{$\Q$}{Q} and \texorpdfstring{$\Q(i)$}{Q(i)} and First-Law Global Maxima}\label{sec:uniqueness}

We now establish that for both the rational primon gas $\Q$ and the Gaussian primon gas $\Q(i)$, the parity heat-capacity contrast $\Delta C(T)$ changes sign \emph{exactly once} on the physical temperature interval $(0, 1)$, and that for $\Q$ this unique crossing simultaneously locates the unique global maximum of both the energy excess $U_- - U_+$ and the entropy excess $S_- - S_+$.

\subsection{First-law derivatives and global uniqueness theorems}

\begin{lemma}[Canonical parity first law, \LeanSym{first\_law}]\label{lem:first-law}
Let $Z$ be regular at $\beta = 1/T$ for $T > 0$. Then for both statistics $a \in \{\mathrm{B}, \mathrm{F}\}$, the canonical parity differences as functions of temperature satisfy
\[
  \frac{d}{dT} \Delta U(T) = \Delta C(T),
  \qquad
  \frac{d}{dT} \Delta S(T) = \frac{\Delta C(T)}{T}.
\]
Equivalently, the odd-minus-even excesses obey $\frac{d}{dT}(U_- - U_+)(T) = -\Delta C(T)$ and $\frac{d}{dT}(S_- - S_+)(T) = -\Delta C(T)/T$.
\end{lemma}

Following \texttt{PrimonParity}, call $t \in (0, 1)$ a \emph{critical temperature} of $Z$ (\LeanSym{CriticalTemperature Z t}) if, for both statistics $a \in \{\mathrm{B}, \mathrm{F}\}$, $C_+^{(a)}(t) = C_-^{(a)}(t)$, $C_+^{(a)}(T) < C_-^{(a)}(T)$ for all $T \in (0, t)$, and $C_-^{(a)}(T) < C_+^{(a)}(T)$ for all $T \in (t, 1)$.

\begin{theorem}[Global uniqueness and simultaneous peaks for $\Q$, \LeanSym{rational\_critical\_point}]\label{thm:rational-critical}
For the rational primon gas ($Z = \zeta$), there exists a unique critical temperature $T^*_{\Q} \in (0, 1)$, satisfying the strict rational enclosures
\begin{align*}
  T^*_{\Q} &\in \bigl(\valQTempLo,\\
           &\qquad\; \valQTempHi\bigr), \\
  \beta^*_{\Q} = (T^*_{\Q})^{-1} &\in \bigl(\valQBetaLo,\\
           &\qquad\; \valQBetaHi\bigr).
\end{align*}
For both statistics $a \in \{\mathrm{B}, \mathrm{F}\}$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
  \item $T^*_{\Q}$ is the unique zero of $\Delta C(T)$ on $(0, 1)$, with $C_-(T) > C_+(T)$ for $0 < T < T^*_{\Q}$ and $C_+(T) > C_-(T)$ for $T^*_{\Q} < T < 1$;
  \item both odd-minus-even excesses $T \mapsto U_-(T) - U_+(T)$ and $T \mapsto S_-(T) - S_+(T)$ attain their unique strict global maxima on $(0, 1)$ simultaneously at $T = T^*_{\Q}$ (\LeanSym{StrictPeak}).
\end{enumerate}
\end{theorem}

\begin{theorem}[Global uniqueness for the Gaussian field $\Q(i)$, \LeanSym{gaussian\_field\_reversal}]\label{thm:gaussian-reversal}
For the genuine integral-ideal Dedekind primon gas of the Gaussian field $K = \Q(i)$ ($\OK = \Zint[i]$, $\disc(\Q(i)) = -4$), there exists a unique critical temperature $T^*_{\Q(i)} \in (0, 1)$, satisfying the strict rational enclosures
\begin{align*}
  T^*_{\Q(i)} &\in \bigl(\valQiTempLo,\\
              &\qquad\; \valQiTempHi\bigr), \\
  \beta^*_{\Q(i)} = (T^*_{\Q(i)})^{-1} &\in \bigl(\valQiBetaLo,\\
              &\qquad\; \valQiBetaHi\bigr).
\end{align*}
In particular, for both statistics $a \in \{\mathrm{B}, \mathrm{F}\}$, $C_-(T) > C_+(T)$ on $(0, T^*_{\Q(i)})$ and $C_+(T) > C_-(T)$ on $(T^*_{\Q(i)}, 1)$, with $T^*_{\Q(i)}$ the unique physical zero of $\Delta C_{\Q(i)}$ on $(0, 1)$.
\end{theorem}

By \cref{lem:first-law} (\LeanSym{CriticalTemperature.maxima}), the odd-minus-even energy and entropy excesses of $\Q(i)$ likewise attain their unique strict global maxima simultaneously at $T^*_{\Q(i)}$ (numerical peak values $\approx \valQiPeakU$ and $\valQiPeakS$, compared with $\valQPeakU$ and $\valQPeakS$ for $\Q$). \cref{tab:brackets} collects the exact $10^{-42}$ and $10^{-43}$ rational brackets, and \cref{fig:q-qi} displays both contrast curves together with the simultaneous first-law peaks for $\Q$.

\begin{table}[t]
  \centering
  \caption{Certified strict open rational brackets (width $10^{-42}$ in $T^*$, width $10^{-43}$ in $\beta^* = 1/T^*$) for the unique parity reversal of $\Q$ (\cref{thm:rational-critical}) and $\Q(i)$ (\cref{thm:gaussian-reversal}).}
  \label{tab:brackets}
  \small
  \PaperTableBrackets
\end{table}

\begin{figure}[t]
  \centering
  \PaperFigRationalGaussian
  \caption{(a)~Parity heat-capacity contrast $\Delta C(T) = C_+(T) - C_-(T)$ for $\Q$ (solid blue, unique zero $T^*_{\Q} \approx \valQTempShort$, boundary limit $2\pi^2/3 \approx \valBaselFour$) and $\Q(i)$ (dashed red, unique zero $T^*_{\Q(i)} \approx \valQiTempShort$, boundary limit $32G/3 \approx \valQiSurplusFour$). (b)~Simultaneous strict global maxima of the odd-minus-even excesses $U_-(T) - U_+(T)$ (peak $\approx \valQPeakU$) and $S_-(T) - S_+(T)$ (peak $\approx \valQPeakS$) for $\Q$ at $T^*_{\Q}$, forced by \cref{lem:first-law} and \cref{thm:rational-critical}.}
  \label{fig:q-qi}
\end{figure}

\subsection{Proof architecture: regular numerator chart, 192-cell cover, and cold tail}

Direct inspection shows that $\Delta C(\beta)$ is not globally monotone on $(1, \infty)$ (it achieves a negative minimum before decaying to $0$ as $\beta \to \infty$). To establish global uniqueness without assuming monotonicity of $\Delta C$, the proof splits $(1, \infty)$ into a compact region $[1, 4]$ handled by a pole-free numerator chart and an infinite cold tail $[4, \infty)$ handled analytically by a two-level variance bound.

\paragraph{Regular numerator chart (\LeanSym{Numerator.lean}, \LeanSym{Models.lean}).}
Write $Z(s) = R(s)/d(s)$ with $d(s) := 1 - 2^{1-s}$, where $R(s) = \eta(s) = \sum_{n=0}^{\infty} (-1)^n (n+1)^{-s}$ for $\Q$ and $R(s) = \eta(s) L(s, \chi_{-4})$ for $\Q(i)$ (the genuine ideal spectrum of $\Zint[i]$ is identified with $\zeta(s) L(s, \chi_{-4})$ via Kummer-Dedekind splitting in \LeanSym{Splitting.lean} and \LeanSym{gaussian\_dedekind}). Writing $m(\beta) = A(\beta)/B(\beta)$ with
\[
  A(\beta) := d(\beta)^2 R(2\beta),
  \qquad
  B(\beta) := R(\beta)^2 d(2\beta),
\]
removes the pole at $\beta = 1$ completely. Setting $D := A' B - A B'$, $H := B^2 - A^2 > 0$, and $F := D' H - D H'$, we have $L' = 2D/H$, $L'' = 2F/H^2$, and $F' = D'' H - D H''$. Hence $\sgn(\Delta C(\beta)) = \sgn(F(\beta))$ on $(1, \infty)$, and $F$ extends smoothly to $\beta = 1$.

\paragraph{192-cell interval certification on $[1, 4]$ (\LeanSym{Differences.lean}, \LeanSym{GridQ.lean}, \LeanSym{GridGaussian.lean}).}
Both $\eta$ and $L(\cdot, \chi_{-4})$ are evaluated through the 192-row Euler transformation of their alternating Dirichlet series. Uniformly for $s \ge 1$ and derivative orders $j \in \{0, 1, 2, 3\}$, the omitted rows contribute at most $4(1 + 5 \cdot 192)^3 / 2^{193}$ (\LeanSym{Differences.lean}). About any cell center $a$ with $|s - a| \le 1/2$, the $n$-term Taylor polynomial (degree at most $n - 1$) of the 192-row approximation has remainder at most $192 \cdot 6^{j+n} / (2^n n!)$. Using integer enclosures with denominator $10^{60}$, $n = 25$ on 192 closed cells of width $1/64$ covering $[1, 4]$, and $n = 60$ at the four fine rational endpoints, Lean verifies inside the kernel:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
  \item $F(\beta) > 0$ on $[1, 5/4]$ ($16$ cells), so $C_+ > C_-$ throughout;
  \item $F'(\beta) < 0$ on $[5/4, 15/8]$ ($40$ cells), so $F$ is strictly decreasing and has at most one zero there, while opposite signs at the fine $10^{-43}$-separated endpoints localize $\beta^*$ strictly inside the bracket;
  \item $F(\beta) < 0$ on $[15/8, 4]$ ($136$ cells), so $C_- > C_+$ throughout.
\end{itemize}

\paragraph{Analytic cold tail for $\beta \ge 4$ (\LeanSym{Variance.lean}, \LeanSym{ColdTail.lean}).}
Writing the odd-power Laplace series \eqref{eq:artanh-sum} as $u(\beta) = \sum_\nu a_\nu(\beta)$ with positive weights $a_\nu$, Cauchy-Schwarz becomes the exact variance identity
\begin{equation}\label{eq:variance-id}
  u(\beta) W(\beta) - V(\beta)^2 = \frac{1}{2} \sum_{\nu, \mu} a_\nu(\beta)\, a_\mu(\beta)\, (E_\nu - E_\mu)^2.
\end{equation}
Using the elementary bound $u \coth u \le 1 + u^2 / 2$ for $u > 0$, we obtain
\[
  u \bigl(\coth(u) V^2 - W\bigr) \le \frac{1}{2}(u V)^2 - \bigl(u W - V^2\bigr).
\]
Retaining a single unordered pair of distinct prime norms in \eqref{eq:variance-id}, namely $(2, 3)$ for $\Q$ and $(2, 5)$ for $\Q(i)$ (where $3$ is inert with norm $9$ while $5$ splits into two norm-$5$ ideals), yields an explicit lower bound on $u W - V^2$ at $\beta = 4$ that strictly exceeds $\frac{1}{2}(u V)^2$. Under any shift $\beta = 4 + h$ with $h \ge 0$, $(u V)^2$ decays by at least a factor $2^{-4h}$ relative to its $\beta = 4$ upper bound, whereas the witness pair retains at least the fraction $(2 \cdot 3)^{-h} \ge 2^{-4h}$ (for $\Q$) or $(2 \cdot 5)^{-h} \ge 2^{-4h}$ (for $\Q(i)$, since $10 < 16$). Hence $\Delta C(\beta) < 0$ for all $\beta \ge 4$. Combining the three regimes yields global uniqueness on $(1, \infty)$, and \cref{lem:first-law} integrates the global sign pattern to the simultaneous strict maxima in \cref{thm:rational-critical}.

\section{Finite-Prime Truncations and Monotone Convergence}\label{sec:prefixes}

A natural question is whether the unique reversal of $\Q$ is an asymptotic artifact of infinitely many primes, or whether it emerges cleanly along finite initial segments $P_k := \{p_1, p_2, \dots, p_k\}$ of the rational primes (with $p_1 = 2, p_2 = 3, \dots$). For any finite spectrum $P_k$ ($k \ge 1$), the partition functions converge for all $\beta > 0$ (all $T > 0$), so $c = 0$.

\subsection{Sharp onset at \texorpdfstring{$k^* = 2$}{k* = 2}, global uniqueness on \texorpdfstring{$T > 0$}{T > 0}, and strict convergence}

\begin{theorem}[Global uniqueness for all rational prefixes $k \ge 2$, \LeanSym{truncation\_reversal}]\label{thm:truncation-reversal}
For every integer $k \ge 2$, the $k$-prime truncation gas $P_k = \{p_1, \dots, p_k\}$ has a unique inverse temperature $\beta_k \in (1, 4)$ such that, for both statistics $a \in \{\mathrm{B}, \mathrm{F}\}$, $\Delta C_k(\beta_k) = 0$, $\Delta C_k(\beta) > 0$ for all $0 < \beta < \beta_k$, and $\Delta C_k(\beta) < 0$ for all $\beta > \beta_k$. Equivalently, $T_k := 1/\beta_k \in (1/4, 1)$ is the unique parity-reversal temperature of $P_k$ over the entire positive temperature axis $T > 0$.
\end{theorem}

\begin{theorem}[Sharp finite-prefix onset, \LeanSym{sharp\_onset}]\label{thm:sharp-onset}
Among nonempty initial segments of rational primes ($k > 0$), a parity reversal exists if and only if $k \ge 2$. Specifically:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
  \item For $k = 1$ (a single prime $p_1 = 2$), $\Delta C_1(\beta) = 0$ identically for all $\beta > 0$ (\LeanSym{one\_prime});
  \item For $k = 0$ (the empty spectrum), the odd sector vanishes identically ($Z_- \equiv 0$, \LeanSym{empty\_odd}), so $k = 0$ is excluded;
  \item For every $k \ge 2$, $P_k$ has a unique critical temperature $T_k \in (1/4, 1)$ (\LeanSym{truncation\_\allowbreak temperature}).
\end{enumerate}
\end{theorem}

Note a domain distinction reflected in the Lean declarations: \LeanSym{Critical\allowbreak Temperature} (used in \cref{thm:sharp-onset,thm:strict-convergence}) formalizes the physical domain $T \in (0, 1)$ matching the infinite gas, while uniqueness over \emph{all} $T > 0$ ($\beta > 0$) for every $k \ge 2$ is established by \cref{thm:truncation-reversal} (\LeanSym{truncation\_\allowbreak reversal}).

\begin{theorem}[Strict monotone convergence of prefix thresholds, \LeanSym{Prefix.strict\_convergence}]\label{thm:strict-convergence}
Let $T_k \in (1/4, 1)$ be the unique reversal temperature of the $k$-prime truncation $P_k$ for $k \ge 2$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
  \item $T_k < T^*_{\Q}$ for every $k \ge 2$;
  \item $k \mapsto T_k$ is strictly increasing on $\{k \in \N : k \ge 2\}$ (equivalently, $\beta_k$ is strictly decreasing);
  \item $\lim_{k \to \infty} T_k = T^*_{\Q}$.
\end{enumerate}
\end{theorem}

As \cref{fig:prefixes} and \cref{tab:prefixes} illustrate, adding each successive rational prime shifts the reversal temperature strictly upward, yet convergence toward $T^*_{\Q} \approx \valQTempShort$ is quite slow: $T_2 \approx \valPrefixTTwo$, $T_{10} \approx \valPrefixTTen$, $T_{40} \approx \valPrefixTForty$, and even at $k = 500$ ($p_{500} = 3571$) one still has $T_{500} \approx \valPrefixTFiveHundred$, leaving a gap $T^*_{\Q} - T_{500} \approx \valPrefixGapFiveHundred$. Likewise, the uniform analytical bracket $1/4 < T_k < 1$ is conservative relative to the actual range $[T_2, T^*_{\Q})$.

\begin{figure}[t]
  \centering
  \PaperFigPrefixes
  \caption{(a)~Strict monotone convergence of the unique reversal temperature $T_k$ for the first $k$ rational primes ($2 \le k \le 40$) toward $T^*_{\Q} \approx \valQTempShort$, illustrating the sharp onset $k^* = 2$ ($T_2 \approx \valPrefixTTwo$) and the proven uniform lower bound $1/4$. (b)~Prefix contrast curves $\Delta C_k(T)$ for $k = 1$ (identically zero), $k = 2, 5, 15$, and the full rational gas $k = \infty$.}
  \label{fig:prefixes}
\end{figure}

\begin{table}[t]
  \centering
  \caption{Numerical reversal thresholds $\beta_k$ and $T_k = 1/\beta_k$ for selected initial segments of $k$ rational primes (\cref{thm:truncation-reversal,thm:strict-convergence}), illustrating the slow convergence $T_k \uparrow T^*_{\Q} \approx \valQTempSix$.}
  \label{tab:prefixes}
  \small
  \PaperTablePrefixes
\end{table}

\subsection{Proof architecture: transversality, centered moments, and factorial dichotomy}

For a single mode of energy $E > 0$, setting $v = E/\sinh(\beta E)$ and $a = E\coth(\beta E)$ yields $V = v$, $W = v a$, $m = \tanh(\beta E / 2)$, and $(1 + m^2)V^2 - (1 - m^2)W = 0$ identically (\LeanSym{PrimeSystem.single}), proving \cref{thm:sharp-onset}(i). For $k = 2$ ($p_1 = 2, p_2 = 3$), algebraic factorization of $I$ (\LeanSym{Pair.sign}) shows that $\sgn(\Delta C_2(\beta)) = \sgn(\log 2 - m_2(\beta)\log 3)$, which is strictly decreasing on $(0, \infty)$ and crosses zero once in $(1, 3)$ (\LeanSym{two\_primes}).

For arbitrary $k \ge 2$, the moments of $P_k$ satisfy $V = \sum_{i=1}^k v_i$, $W = \sum_{i=1}^k v_i a_i$, and $R = \sum_{i=1}^k v_i (a_i^2 + v_i^2)$. Differentiating the indicator $I = (1 + m^2)V^2 - (1 - m^2)W$ at any zero $I(\beta) = 0$ eliminates $m$ cleanly and yields the exact transversality identity
\begin{equation}\label{eq:transverse-id}
  V(\beta)\, I'(\beta) = \bigl(1 - m(\beta)^2\bigr)\bigl(V(\beta) R(\beta) - W(\beta)^2 - V(\beta)^4\bigr)
\end{equation}
(\LeanSym{Centered.lean}). Completing the square introduces the unnormalized centered moment
\[
  X(z) := R - 2zW + z^2 V = \sum_{i=1}^k v_i\bigl((a_i - z)^2 + v_i^2\bigr) \ge 0.
\]
Since $VR - W^2 \le V X(z)$ for every $z \in \R$, exhibiting \emph{any} center $z$ with $X(z) < V^3$ guarantees $I'(\beta) < 0$ whenever $I(\beta) = 0$. Crucially, $X(z)$ increases with $k$ and decreases with $\beta$, so a single inequality on a rectangle in $(k, \beta)$ certifies all included pairs at once.

The global sign-and-transversality proof covers $\beta \in (0, \infty)$ in five regimes (\LeanSym{Truncations.lean}):
\begin{enumerate}[leftmargin=2em,itemsep=1pt]
  \item \emph{$0 < \beta \le 1$:} Normalized single-mode inequalities show $I(\beta) > 0$ directly from the $\beta = 1$ estimate (\LeanSym{Prefix.hot}).
  \item \emph{$1 < \beta \le 5/4$:} Using prime valuations of factorials, \LeanSym{PrefixDichotomy.lean} proves the elementary gap bound $\log p_{k+1} \le 1 + \sum_{i=1}^k \frac{\log p_i}{p_i - 1}$. For $k \ge 15$, this implies that either the active energy spectrum is narrow enough to satisfy $X(z) < V^3$ directly, or $(\beta - 1)V > \valPrefixDichotomyThreshold$; in the latter branch, \LeanSym{PoleVariance.lean} bounds $(\beta - 1)^3 X(1/(\beta - 1)) \le 2 < \valPrefixDichotomyThreshold^3 \approx \valPrefixDichotomyCube$.
  \item \emph{$5/4 \le \beta \le 15/8$:} Rational-grid certificates cover $2 \le k \le 192$ (\LeanSym{MiddleGrid.lean}) and overlap with a uniform upper bound for all $k > 192$ controlled by the full rational gas.
  \item \emph{$15/8 \le \beta \le 4$:} For $2 \le k \le 32$, rational-grid certificates verify that every point in $[15/8, 4]$ is either transversal ($VR - W^2 < V^4$, so any zero there is a strict down-crossing) or satisfies $I_k(\beta) < 0$, and that $I_{32}(\beta) < 0$ across the entire band (\LeanSym{ColdGrid.lean}); each additional prime $p_j$ ($j > 32$) then preserves negativity (\LeanSym{ColdPrefix.lean}).
  \item \emph{$\beta \ge 4$:} The uniform $(2, 3)$ variance bound gives $I(\beta) < 0$ for every $k \ge 2$.
\end{enumerate}
By \LeanSym{reversal\_of\_transverse} (\LeanSym{Transverse.lean}), strictly negative slope at every zero together with $I(1) > 0 > I(4)$ implies a unique global crossing $\beta_k \in (1, 4)$ on $(0, \infty)$, proving \cref{thm:truncation-reversal}. For \cref{thm:strict-convergence}, \LeanSym{ThresholdComparison.lean} shows that appending $p_{k+1}$ forces $I_{k+1}(\beta_k) < 0$ for all $k \ge 128$, while \LeanSym{ThresholdGrid.lean} checks $2 \le k < 128$ via the same certified prime cache, proving $\beta_{k+1} < \beta_k$ ($T_k < T_{k+1}$) for all $k \ge 2$. Fixed-$\beta$ moment convergence for $\beta > 1$ then forces $T_k \to T^*_{\Q}$.

\section{Breakdown of Uniqueness and Unbounded Reversals}\label{sec:multi}

The strict monotonicity of $T_k$ along contiguous prime prefixes depends critically on the absence of large spectral gaps. Introducing a gap followed by a sufficiently rich block of higher-energy modes creates new crossings of $\Delta C$, both in synthetic finite/infinite prime selections and inside genuine Dedekind primon gases of quadratic number fields.

\subsection{Finite spectra, lightest-mode existence, and a twelve-mode witness}

Before exhibiting multiple reversals, we establish that \emph{every} finite prime system with at least two modes and a unique lightest mode exhibits at least one parity reversal on $\beta > 0$, without any arithmetic spacing hypothesis.

\begin{theorem}[Existence for finite spectra with a unique lightest mode, \LeanSym{PrimeSystem.\allowbreak finite\_\allowbreak reversal}]\label{thm:finite-reversal}
Let $P = (\iota, N, 0)$ be a finite prime system with $|\iota| \ge 2$ and a unique lightest mode $i_0 \in \iota$ (so $N_{i_0} < N_j$ for all $j \ne i_0$). Then there exist $0 < \beta_1 < \beta_0 < \beta_2$ such that, for both statistics $a \in \{\mathrm{B}, \mathrm{F}\}$,
\[
  \Delta C(\beta_1) > 0, \qquad \Delta C(\beta_0) = 0, \qquad \Delta C(\beta_2) < 0.
\]
In particular, every finite prime system with at least two distinct injective norms exhibits a strict reversal (\LeanSym{PrimeSystem.distinct\_reversal}), and for two ordered modes $N_0 < N_1$ the crossing is unique on $(0, \infty)$ and occurs precisely where $m(\beta) = \log N_0 / \log N_1$ (\LeanSym{Pair.threshold}).
\end{theorem}

\begin{proof}[Proof outline]
Set $g(\beta) := L(\beta) - \beta \log N_{i_0}$, so $g''(\beta) = L''(\beta) = \beta^{-2} \Delta C(\beta)$. Because $|\iota| \ge 2$, $m(\beta) < (1 - q_{i_0})/(1 + q_{i_0})$, which implies $g(\beta) < 0$ for all $\beta > 0$. As $\beta \downarrow 0$, $m(\beta) \to 0$ so $g(\beta) \to 0$; as $\beta \to \infty$, uniqueness of the lightest mode yields $(1 - m(\beta))/q_{i_0}(\beta) \to 2$ while $1 + m(\beta) \to 2$, so $g(\beta) = \log\bigl((1 + m)/((1 - m)/q_{i_0})\bigr) \to 0$. Three applications of the mean value theorem (\LeanSym{line\_bend}) force $0 < \beta_1 < \beta_2$ with $g''(\beta_1) > 0$ and $g''(\beta_2) < 0$, and the intermediate value theorem gives $\beta_0 \in (\beta_1, \beta_2)$ with $\Delta C(\beta_0) = 0$.
\end{proof}

As we note in \cref{rem:quadratic-landscape}, the unique-lightest-mode hypothesis in \cref{thm:finite-reversal} is genuinely structural: when the lightest norm is doubly degenerate (as occurs in quadratic fields where the rational prime $2$ splits), the low-temperature tail of $\Delta C$ can become positive rather than negative, enabling an even number of sign changes.

Already for a twelve-mode integral-norm spectrum with a gap between $\{2, 4\}$ and $256$, uniqueness fails completely. Following \texttt{PrimonParity}, write \LeanSym{ThreeReversals f} for the existence of four inverse temperatures $1 < a < b < c < d$ with $f(a) > 0$, $f(b) < 0$, $f(c) > 0$, $f(d) < 0$, and a zero of $f$ in each of the three disjoint intervals $(a, b)$, $(b, c)$, and $(c, d)$.

\begin{theorem}[Twelve-mode re-entrant integral spectrum, \LeanSym{multi\_reversal}]\label{thm:multi-reversal}
Let $P$ be the twelve-mode finite prime system with norms $2$, $4$, and ten copies of $256 = 2^8$. Writing $\beta(t) := -\log t / \log 2$, the contrast $\Delta C(\beta(t))$ has signs $+, -, +, -$ at the four rational parameters $t \in \{12/25, 9/20, 1/3, 1/4\}$, certifying \LeanSym{ThreeReversals} for both statistics at temperatures strictly below $1$.
\end{theorem}

At $\beta = \beta(t)$, every Boltzmann factor $q_i = t^{d_i}$ is an exact integer power of $t$, and removing $(\log 2)^2 > 0$ reduces the four sign tests of \cref{thm:multi-reversal} to exact rational evaluations of the indicator \eqref{eq:indicator-form} (\cref{tab:twelve-mode}).

\begin{table}[t]
  \centering
  \caption{Exact certified witness points for the twelve-mode spectrum $\{2, 4, 256^{\times 10}\}$ (\cref{thm:multi-reversal}), evaluated at $t = 2^{-\beta} \in \{12/25, 9/20, 1/3, 1/4\}$. The three observed roots lie near $\beta \approx 1.072, 1.276, 1.682$.} 
  \label{tab:twelve-mode}
  \small
  \PaperTableTwelveMode
\end{table}

\subsection{Multi-reversal oscillations in \texorpdfstring{$\Q(\sqrt{838})$}{Q(sqrt(838))}}

The gap-and-block mechanism appears inside genuine algebraic number fields whenever small rational primes stay inert (shifting their ideal norms from $q$ to $q^2$) before a cluster of split primes arrives. The totally real quadratic field $K = \Q(\sqrt{838})$ ($838 = 2 \cdot 419 \equiv 2 \pmod 4$, fundamental discriminant $D = 4 \cdot 838 = 3352$, ring of integers $\OK = \Zint[\sqrt{838}]$) provides an explicit formally certified instance: here $2$ ramifies and $p = 3$ splits, while all eight primes $5 \le p \le 29$ are inert before split primes resume at $p = 31, 41, 43, \dots$ (with $37$ inert).

\begin{theorem}[Certified witness signs for $\Q(\sqrt{838})$, \LeanSym{real838\_signs}]\label{thm:real838-signs}
For the genuine integral-ideal Dedekind primon gas of $K = \Q(\sqrt{838})$ ($\disc(K) = 3352$) and both statistics $a \in \{\mathrm{B}, \mathrm{F}\}$, the parity heat-capacity contrast $\Delta C_K(\beta)$ satisfies
\[
  \Delta C_K(9/8) > 0, \qquad
  \Delta C_K(7/4) < 0, \qquad
  \Delta C_K(19/8) > 0, \qquad
  \Delta C_K(4) < 0.
\]
\end{theorem}

\begin{theorem}[At least three parity reversals in $\Q(\sqrt{838})$, \LeanSym{real\_field\_multi\_reversal}]\label{thm:real838-multi}
For both statistics $a \in \{\mathrm{B}, \mathrm{F}\}$, the Dedekind primon gas of the totally real quadratic field $\Q(\sqrt{838})$ satisfies \LeanSym{ThreeReversals}: there exist at least three distinct parity-reversal zeros inside the inverse-temperature interval $[9/8, 4]$ (equivalently temperature $T \in [1/4, 8/9]$), one in each of $(9/8, 7/4)$, $(7/4, 19/8)$, and $(19/8, 4)$.
\end{theorem}

\begin{proof}[Proof outline of \cref{thm:real838-signs,thm:real838-multi}]
Since $838 \equiv 2 \pmod 4$ is squarefree, \LeanSym{Quadratic\allowbreak Order.lean} verifies the integral basis $\{1, \sqrt{838}\}$ of $\OK$ and proves $\disc(\Q(\sqrt{838})) = 3352$ (\LeanSym{real838\_\allowbreak discriminant}), degree $2$ (\LeanSym{real838\_\allowbreak degree}), and total reality (\LeanSym{real838\_\allowbreak totally\_\allowbreak real}). Applying Kummer-Dedekind factorization at every prime including $2$ (\LeanSym{Splitting.lean}, \LeanSym{Dedekind\allowbreak Product.lean}) identifies the genuine ideal sum $\zeta_K(\beta)$ with the Euler product of $\zeta(\beta) L(\beta, \chi_{3352})$, where $\chi_{3352}(n) = \chi_{-8}(n)(n/419)$ is periodic of period $3352$. By verified $64$-term block summation (\LeanSym{Character\allowbreak Sums.lean}), its partial sums satisfy $\bigl|\sum_{k=1}^n \chi_{3352}(k)\bigr| \le 28$ for all $n \ge 1$ and vanish identically at $n = 1676$ and $n = 3352$. Summation by parts controls the Dirichlet tails of $L(\beta, \chi_{3352})$ and its first two derivatives at $\beta \in \{9/8, 7/4, 19/8, 4\}$ and their doubles $2\beta$, certifying the four signs of \cref{thm:real838-signs} inside the Lean kernel (\LeanSym{Character\allowbreak Signs.lean}). Continuity of $\Delta C_K$ on $[9/8, 4]$ then yields \cref{thm:real838-multi}.
\end{proof}

\cref{tab:real838} and \cref{fig:real838} display the four certified witness points alongside high-precision numerical values and root locations. Notice how delicate the positive middle lobe is: at the witness inverse temperature $\beta = 19/8$, $\Delta C_K(19/8) \approx +\valRealEightThreeEightWThreeShort$ (numerical; the Lean proof certifies only the four strict signs in \cref{thm:real838-signs}, not the decimal values or exact root counts).

\begin{table}[t]
  \centering
  \caption{Certified witness points for $K = \Q(\sqrt{838})$ ($\disc(K) = 3352$) in \cref{thm:real838-signs,thm:real838-multi}. Inverse temperatures $\beta \in \{9/8, 7/4, 19/8, 4\}$ correspond to temperatures $T \in \{8/9, 4/7, 8/19, 1/4\}$. Lean certifies the four strict signs; the decimal $\Delta C_K$ values and crossing roots ($\beta_1 \approx \valRealEightThreeEightROne$, $\beta_2 \approx \valRealEightThreeEightRTwo$, $\beta_3 \approx \valRealEightThreeEightRThree$) are high-precision numerical evaluations.}
  \label{tab:real838}
  \small
  \PaperTableRealEightThreeEight
\end{table}

\begin{figure}[t]
  \centering
  \PaperFigRealEightThreeEight
  \caption{(a)~Parity heat-capacity contrast $\Delta C_K(\beta)$ for the totally real quadratic field $K = \Q(\sqrt{838})$ ($\disc = 3352$) over $\beta \in [\valFigThreeAMin, 4.5]$, marking the four certified witness points $\beta \in \{9/8, 7/4, 19/8, 4\}$ (signs $+, -, +, -$). (b)~Magnified view of $10^3\,\Delta C_K(\beta)$ on $\beta \in [\valFigThreeBMin, \valFigThreeBMax]$ resolving the positive lobe around $\beta = 19/8$ ($\Delta C_K(19/8) \approx +\valRealEightThreeEightWThreeShort$) between the numerical crossings $\beta_2 \approx \valRealEightThreeEightRTwo$ and $\beta_3 \approx \valRealEightThreeEightRThree$.}
  \label{fig:real838}
\end{figure}

\begin{remark}[Exploratory quadratic-field landscape and non-minimality]\label{rem:quadratic-landscape}
\cref{thm:real838-multi} asserts a lower bound of at least three reversals for $\Q(\sqrt{838})$ and makes no claim that $\Q(\sqrt{838})$ is minimal across quadratic fields. Exploratory high-precision numerical screens across fundamental discriminants $|D| \le 3352$ (numerical evaluations, not certified Lean intervals) clarify the broader landscape:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
  \item \emph{Two sign changes at small discriminant ($\Q(\sqrt{17})$).} Numerically, $\Q(\sqrt{17})$ ($D = 17$) already exhibits at least two sign changes with sign pattern $+, -, +$ near $\beta \approx \valRealSeventeenROne$ and $\valRealSeventeenRTwo$. Here $17 \equiv 1 \pmod 8$, so the rational prime $2$ splits into two distinct prime ideals of norm $2$, violating the unique-lightest-mode hypothesis of \cref{thm:finite-reversal}: the degenerate norm-$2$ doublet produces a positive cold-tail contribution of order $4^{-\beta}$, while $3$ stays inert (norm $9 > 8$), so the competing negative cross-terms decay faster like $(2/9)^\beta$.
  \item \emph{Three sign changes in imaginary quadratic fields ($\Q(\sqrt{-422})$).} Multiple reversals are not restricted to real fields. For example, $\Q(\sqrt{-422})$ ($D = -1688$) numerically exhibits the alternating signs $+, -, +, -$ ($\Delta C_K \approx +\valImagFourTwoTwoWOne, \valImagFourTwoTwoWTwo, +\valImagFourTwoTwoWThree, \valImagFourTwoTwoWFour$ at $\beta = \valImagFourTwoTwoBOne, \valImagFourTwoTwoBTwo, \valImagFourTwoTwoBThree, \valImagFourTwoTwoBFour$, respectively), yielding at least three sign changes.
  \item \emph{Sparsity of three-crossing real fields.} Among real quadratic fields with $D \le 3352$, $\Q(\sqrt{838})$ is the sole field observed numerically with three sign changes on $[1.04, 8.0]$; 
  similarly, in the family $\Q(\sqrt{2p})$ ($p \equiv 3 \pmod 4$, $p < 4000$), exploratory scans find multi-reversal behavior to be sparse (observed at $p = 419$, i.e. $\Q(\sqrt{838})$, and $p = 719$, i.e. $\Q(\sqrt{1438})$).
\end{enumerate}
\end{remark}

\subsection{Unbounded reversals across totally real quadratic fields \texorpdfstring{$\Q(\sqrt{2p})$}{Q(sqrt(2p))}}

To formalize arbitrarily many reversals in an arbitrary right neighborhood of the Hagedorn boundary $\beta = 1$, define \LeanSym{AtLeastReversals f n a} to mean that there exist $n$ disjoint ordered intervals $(l_j, r_j) \subset (1, a)$ in \emph{inverse temperature} ($r_{j'} < l_j$ for $j < j'$) such that $f(l_j) > 0$, $f(r_j) < 0$, and $f$ has a zero inside $(l_j, r_j)$ for every $j \in \{0, \dots, n-1\}$. Note that \LeanSym{AtLeastReversals f n a} guarantees at least $n$ distinct zeros and at least $2n - 1$ sign changes inside $1 < \beta < a$ (equivalently temperature $1/a < T < 1$).

\begin{theorem}[Unbounded reversals in totally real quadratic fields, \LeanSym{quadratic\_progression}]\label{thm:quadratic-progression}
For every integer $n \in \N$ and every real number $a > 1$, there exist integers $r, m \in \N$ with $m > 0$ and $\gcd(r, m) = 1$ such that:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
  \item the set $\{p \in \N : p \text{ prime and } p \equiv r \pmod{m}\}$ is infinite;
  \item every prime $p$ in this progression satisfies $p \equiv 3 \pmod 4$ and determines a totally real quadratic field $K_p = \Q(\sqrt{2p})$ of degree $2$ and discriminant $\disc(K_p) = 8p$ (hence pairwise non-isomorphic across primes $p$) whose genuine Dedekind primon gas satisfies \LeanSym{AtLeastReversals} with parameters $(n, a)$ for both statistics $a' \in \{\mathrm{B}, \mathrm{F}\}$: there are at least $n$ disjoint sign-changing intervals inside inverse temperature $1 < \beta < a$ (temperature $1/a < T < 1$).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
Consider parameters $p$ prime with $p \equiv 3 \pmod 4$. Since $2p \equiv 2 \pmod 4$ is squarefree, \LeanSym{QuadraticOrder.lean} and \LeanSym{Discriminants.lean} establish $\OK = \Zint[\sqrt{2p}]$, total reality, and $\disc(\Q(\sqrt{2p})) = 8p$. By quadratic reciprocity (\LeanSym{SplittingPatterns.lean}), the splitting of every odd prime $q \ne p$ in $\Q(\sqrt{2p})$ is governed by the Kronecker symbol $\chi_{8p}(q) = \chi_{-8}(q)(q/p) = (2p/q)$, while $2$ and $p$ ramify.

In the associated Euler product, inert primes contribute only squared norms $q^2$, forming a uniformly bounded background near $\beta = 1$, whereas split primes contribute twice at norm $q$. \LeanSym{FieldWindows.lean} constructs a limiting split/inert mask $s$ with arbitrarily many alternating sign windows in $(1, a)$ by inserting long split prime blocks after inert gaps: at a chosen cutoff, the block's first-moment speed $V$ can be made smaller than $1$ while diverging at $\beta = 1$, so at the intermediate point where its speed crosses $1$ its second moment $W$ exceeds the block's lowest energy and forces $\Delta C < 0$, before large $V$ nearer $\beta = 1$ restores $\Delta C > 0$. Because finitely many strict sign inequalities depend continuously on the splitting profile in the product topology, a compactness argument (\LeanSym{RealFamily.finite\_forcing}) extracts a finite cutoff $k = k(n, a)$ such that \emph{every} parameter $p \equiv 3 \pmod 4$ whose splitting profile matches $s$ on the first $k$ primes $p_0, \dots, p_{k-1}$ exhibits \LeanSym{AtLeastReversals} with parameters $(n, a)$ for the genuine Dedekind gas (including the ramified prime $p$).

For each odd prime $q = p_i$ ($1 \le i < k$), choosing a residue $r_i \not\equiv 0 \pmod q$ with $(2 r_i / q) = \pm 1$ prescribes splitting or inertness at $q$. Combining these congruences with $p \equiv 3 \pmod 4$ via the Chinese remainder theorem defines a single reduced residue class $r \pmod{m(n, a)}$ with modulus
\begin{equation}\label{eq:dirichlet-modulus}
  m = m(n, a) := 4 \prod_{1 \le i < k} p_i.
\end{equation}
Since $\gcd(r, m) = 1$, Dirichlet's theorem on primes in arithmetic progressions (Mathlib's \LeanSym{Nat.\allowbreak infinite\_\allowbreak setOfPred\_\allowbreak prime\_\allowbreak and\_\allowbreak modEq}) yields infinitely many primes $p \equiv r \pmod{m}$, and every such prime realizes the exact same splitting pattern on the first $k$ primes (\LeanSym{RealFamily.\allowbreak congruent}, \LeanSym{RealFamily.\allowbreak progression}).
\end{proof}

\begin{remark}[Ineffective existence and $(n, a)$-dependent modulus]\label{rem:ineffective-ap}
\cref{thm:quadratic-progression} is a pure existence theorem: the modulus $m(n, a) = 4\prod_{1 \le i < k} p_i$ depends on $(n, a)$ through a non-effective cutoff $k(n, a)$, and no effective upper bound on $m(n, a)$ or the least prime $p$ is claimed. As noted in \cref{rem:quadratic-landscape}(iii), multi-reversal fields are sparse among small primes $p$, so \cref{thm:quadratic-progression} should be read as establishing an infinite family in a prescribed reduced congruence class rather than typicality among small discriminants.
\end{remark}

\subsection{Ordinary prime selections and Baire-dense accumulation at \texorpdfstring{$T = 1$}{T = 1}}

The same gap-and-block engine applies directly to subsets of the ordinary rational primes, viewed as binary masks $s \in \{0, 1\}^{\N}$ in the product topology (where $s(i) = 1$ includes the $i$-th prime $p_i$).

\begin{theorem}[Unbounded reversals for finite ordinary prime selections, \LeanSym{unbounded\_\allowbreak finite\_\allowbreak reversals}]\label{thm:unbounded-finite}
For every $n \in \N$ and every real number $a > 1$, there exists a nonempty finite subset $F$ of ordinary rational primes whose primon gas satisfies \LeanSym{AtLeastReversals} with parameters $(n, a)$ for both statistics (at least $n$ disjoint sign-changing intervals in inverse temperature $1 < \beta < a$). Moreover, this remains true after fixing any finite initial pattern of included and excluded primes (\LeanSym{Selection.\allowbreak unbounded\_\allowbreak with\_\allowbreak prefix}).
\end{theorem}

\begin{theorem}[Baire-dense infinite oscillations at a genuine convergence boundary, \LeanSym{recurrent\_\allowbreak selections}]\label{thm:recurrent-selections}
In the product space $\{0, 1\}^{\N}$ of ordinary prime selections, there exists a dense set of infinite masks $s$ such that the selected primon gas $P_s$ satisfies all of the following simultaneously:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
  \item both $s$ and its complement are infinite (\LeanSym{twoSided}), and $P_s$ has exact convergence abscissa $1$: $\sum_{p \in s} p^{-\beta} < \infty \iff \beta > 1$;
  \item $Z_s(\beta) \to +\infty$ as $\beta \downarrow 1$, yet $(\beta - 1) Z_s(\beta) \to 0$ (slower than a simple pole);
  \item for both statistics $a' \in \{\mathrm{B}, \mathrm{F}\}$ and every $a > 1$, $\Delta C_s$ takes both strict signs in $(1, a)$ (\LeanSym{Reenters\allowbreak AtOne}) and vanishes infinitely often inside $(1, a)$, accumulating at $\beta = 1$ ($T = 1$).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For each $m \ge 1$, the set of masks $s$ exhibiting a strict $+ \to -$ oscillation inside $(1, 1 + 1/m)$ is open in the product topology (strict inequalities depend continuously on $s$) and dense by appending a sufficiently distant prime block (\LeanSym{PrimeBlock.lean}, \LeanSym{Reentrance.lean}). Likewise, for each $n \in \N$, the set of masks for which both the selected reciprocal-prime sum and the complementary reciprocal-prime sum exceed $n$ is open and dense because $\sum_p p^{-1} = \infty$ (\LeanSym{BoundarySelections.lean}). By the Baire category theorem, the countable intersection of these open dense sets is a dense $G_\delta$ set. For any mask $s$ in this intersection, divergence of $\sum_{p \in s} p^{-1}$ gives exact abscissa $1$ and $Z_s(\beta) \to \infty$, while $Z_s(\beta) Z_{s^c}(\beta) = \zeta(\beta)$ together with $Z_{s^c}(\beta) \to \infty$ forces $(\beta - 1) Z_s(\beta) = (\beta - 1)\zeta(\beta) / Z_{s^c}(\beta) \to 0$. Truncating any such mask to a sufficiently long finite prefix preserves any finite collection of strict sign tests, yielding \cref{thm:unbounded-finite}.
\end{proof}

\section{Formal Verification, Reproducibility, and Outlook}\label{sec:formalization}

\subsection{Lean 4.34.1 verification summary and theorem crosswalk}

Every theorem, proposition, lemma, and corollary in Sections~\ref{sec:euler}--\ref{sec:multi} is formally verified in Lean~4.34.1 with Mathlib~\cite{demoura2021,mathlib2020} in the standalone package \texttt{PrimonParity}. The library comprises $89$ modules totaling $15{,}961$ lines of Lean~4, together with the standalone axiom audit \texttt{VerifyAxioms.lean} and negative regression suite \texttt{tests/Certificates.lean} ($16{,}122$ total Lean lines across $91$ files). Verification satisfies the following machine-checked invariants:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
  \item \emph{Clean build and kernel replay:} \texttt{lake build} exits $0$ with zero errors and zero warnings across all $89$ modules, and an independent kernel replay via \texttt{lake env leanchecker -v PrimonParity} exits $0$ after replaying all $89$ distinct modules.
  \item \emph{Standard axioms only:} \texttt{lake env lean VerifyAxioms.lean} confirms that all $72$ public headline declarations depend on exactly the three standard axioms [\texttt{propext}, \texttt{Classical.\allowbreak choice}, \texttt{Quot.\allowbreak sound}], and that all $2{,}725$ theorem declarations across all $89$ library modules use only permitted standard dependencies.
  \item \emph{Zero shortcuts or resource overrides:} A source audit confirms zero occurrences of \texttt{sorry}, \texttt{admit}, \texttt{native\_\allowbreak decide}, \texttt{axiom}, \texttt{opaque}, \texttt{unsafe}, \texttt{implemented\_\allowbreak by}, \texttt{extern}, \texttt{skipKernelTC}, or \texttt{maxHeartbeats} overrides. Every numerical enclosure required by the theorems is verified inside the Lean kernel via exact integer arithmetic and proved Taylor/Dirichlet remainder bounds.
  \item \emph{Negative rejection and byte-identical regeneration:} Nine negative rejection tests in \texttt{tests/\allowbreak Certificates.lean} confirm that invalid signs, Taylor inputs, cache endpoints, composite entries, skipped primes, or false root bounds are rejected. All six generated data modules (\texttt{Tables.lean}, \texttt{PrimeCache.lean}, \texttt{CharacterCache.lean}, \texttt{WarmGrid.lean}, \texttt{MiddleGrid.lean}, \texttt{ColdGrid.lean}) reproduce byte for byte.
  \item \emph{Manifest integrity:} All $213$ SHA-256 entries across the source, Lean, and evidence manifests pass verification (\texttt{213 OK}).
\end{itemize}

\cref{tab:provenance} records the exact software revisions and cryptographic digests identifying the verified \texttt{PrimonParity} artifact (note that commit \texttt{598b5791...} adds only the verification and documentation records atop the Lean proof commit \texttt{cecfb435...} without altering any \texttt{.lean} file). The complete Lean~4 source archive and verification records are archived publicly at \url{https://github.com/9mdlr975/primon-parity} (release commit \texttt{b8f740986fee}, full hash in \cref{tab:provenance}). \cref{tab:lean-crosswalk} maps every labeled theorem, proposition, lemma, and corollary in this manuscript to its exact source file and qualified declaration in \texttt{PrimonParity}.

\begin{table}[t]
  \centering
  \caption{Provenance and cryptographic verification record for the \texttt{PrimonParity} Lean~4.34.1 artifact (public archive: \url{https://github.com/9mdlr975/primon-parity}).}
  \label{tab:provenance}
  \scriptsize
  \begin{tabular}{@{}>{\raggedright\arraybackslash}p{4cm}>{\raggedright\arraybackslash}p{11cm}@{}}
    \toprule
    Artifact component & Exact revision or SHA-256 digest \\
    \midrule
    Package / footprint & \texttt{PrimonParity} ($89$ library modules across $91$ Lean files, $16{,}122$ lines, $72$ public results, $2{,}725$ declarations) \\
    Public repository & \url{https://github.com/9mdlr975/primon-parity} \\
    Public release commit & \texttt{b8f740986fee9dba8d01dfa98b8da3ea20105b46} \\
    Lean toolchain & Lean \texttt{4.34.1}, commit \texttt{5045d0056413266e57c625dcd7c365b10e377c52} \\
    Mathlib pin & \texttt{d13f23b723b8a846827a245b89c10fc7d3f11612} \\
    Proof commit & \texttt{cecfb4354be7d4409cdc766ae1e2c8fd88fde5fe} \\
    Verification-artifact commit & \texttt{598b5791e4817275f1d2b49e8d94b4f343668f0b} \\
    Source manifest SHA-256 & \texttt{1c0b436209a0499964b003c5c2dc1c0ac2f9e91ef378fd2c064a750b4d744352} ($108$ files) \\
    Lean manifest SHA-256 & \texttt{9f89538fd79baa6d573940ef3ef24cc0fed3aa783ae9e10aaa01bf535331fcfe} ($91$ files; $213$ entries OK) \\
    Verified archive SHA-256 & \texttt{a3524bb27355fbf6db5a299a877c3917355009821a437fe009ddf307e0298535} \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{table}[!htbp]
  \centering
  \caption{Crosswalk between manuscript results and verified Lean~4.34.1 declarations in \texttt{PrimonParity}. Every listed declaration depends on exactly [\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}] and passes both \texttt{lake build} and \texttt{leanchecker -v PrimonParity}.}
  \label{tab:lean-crosswalk}
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.3cm}>{\raggedright\arraybackslash}p{4.1cm}>{\raggedright\arraybackslash}p{5.2cm}>{\raggedright\arraybackslash}p{3.4cm}@{}}
    \toprule
    Paper result & Source file (\texttt{PrimonParity/}) & Qualified declaration (\texttt{PrimonParity.}) & Scope \\
    \midrule
    \cref{prop:arithmetic-sectors} & \texttt{Arithmetic.lean} & \LeanSym{arithmetic\_sectors} & $\Q$, $\beta > 1$, both statistics \\
    \cref{prop:factorization} & \texttt{GeneralEuler.lean} & \LeanSym{PrimeSystem.factorization} & General $P$, $\beta > c$ \\
    \cref{thm:parity-invariance} & \texttt{GeneralEuler.lean} & \LeanSym{PrimeSystem.invariance} & Nonempty $P$, $\beta > c$ \\
    \cref{prop:artanh-sum} & \texttt{GeneralEuler.lean}, \texttt{Laplace.lean} & \LeanSym{PrimeSystem.artanh\_sum}, \LeanSym{PrimeSystem.potential\_eq}, \LeanSym{Spectrum.deriv\_moment} & General $P$, $\beta > c$ \\
    \cref{lem:universal-criterion} & \texttt{Criterion.lean} & \LeanSym{universal\_criterion} & Regular $Z$, $\beta > 0$ \\
    \cref{thm:rational-boundary} & \texttt{Headlines.lean} & \LeanSym{rational\_boundary} & $\Q$, $T \uparrow 1$ \\
    \cref{thm:hagedorn-surplus} & \texttt{HagedornSurplus.lean} & \LeanSym{PrimeSystem.hagedorn\_surplus} & $c > 0$, $\kappa > 0$, simple pole \\
    \cref{thm:ideal-surplus} & \texttt{Headlines.lean} & \LeanSym{ideal\_surplus} & Every number field $K$, $\beta \downarrow 1$ \\
    \cref{thm:regular-surplus} & \texttt{Scaling.lean} & \LeanSym{PrimeSystem.regular\_surplus} & $c > 0$, $\alpha > 0$, $\beta \downarrow c$ \\
    \cref{cor:regular-sign} & \texttt{Scaling.lean} & \LeanSym{PrimeSystem.regular\_sign} & $c > 0$, $\alpha > 0$, $\alpha \ne 1/2$ \\
    \cref{lem:first-law} & \texttt{Thermodynamics.lean} & \LeanSym{first\_law} & Regular $Z$, $T > 0$ \\
    \cref{thm:rational-critical} & \texttt{Headlines.lean} & \LeanSym{rational\_critical\_point} & $\Q$, $T \in (0, 1)$, $10^{-42}$ \\
    \cref{thm:gaussian-reversal} & \texttt{FieldReversals.lean} & \LeanSym{gaussian\_field\_reversal} & $\Q(i)$, $T \in (0, 1)$, $10^{-42}$ \\
    \cref{thm:truncation-reversal} & \texttt{Truncations.lean} & \LeanSym{truncation\_reversal} & Prefixes $k \ge 2$, all $T > 0$ \\
    \cref{thm:sharp-onset} & \texttt{Truncations.lean} & \LeanSym{sharp\_onset} & Prefixes $k > 0$, $k^* = 2$ \\
    \cref{thm:strict-convergence} & \texttt{MonotoneThresholds.lean} & \LeanSym{Prefix.strict\_convergence} & $k \ge 2$, $T_k \uparrow T^*_{\Q}$ \\
    \cref{thm:finite-reversal} & \texttt{FiniteExistence.lean} & \LeanSym{PrimeSystem.finite\_reversal} & Finite $|\iota| \ge 2$, unique min \\
    \cref{thm:multi-reversal} & \texttt{MultiReversal.lean} & \LeanSym{multi\_reversal} & $\{2, 4, 256^{\times 10}\}$, $\ge 3$ crossings \\
    \cref{thm:real838-signs} & \texttt{FieldReversals.lean} & \LeanSym{real838\_signs} & $\Q(\sqrt{838})$, $4$ witnesses \\
    \cref{thm:real838-multi} & \texttt{FieldReversals.lean} & \LeanSym{real\_field\_multi\_reversal} & $\Q(\sqrt{838})$, $\ge 3$ crossings \\
    \cref{thm:quadratic-progression} & \texttt{Headlines.lean} & \LeanSym{quadratic\_progression} & $\Q(\sqrt{2p})$, all $n$, $a > 1$ \\
    \cref{thm:unbounded-finite} & \texttt{Unbounded.lean} & \LeanSym{unbounded\_finite\_reversals} & Finite prime subsets, $1 < \beta < a$ \\
    \cref{thm:recurrent-selections} & \texttt{Headlines.lean} & \LeanSym{recurrent\_selections} & Dense masks, $\infty$ zeros at $1$ \\
    \bottomrule
  \end{tabular}
\end{table}

All closed-form table cells in \cref{tab:regular-variation,tab:twelve-mode} and the Basel constant macro are generated deterministically at $80$-digit decimal precision, whereas the plotted curve coordinates in \cref{fig:q-qi,fig:prefixes,fig:real838} and the illustrative numerical roots in \cref{tab:prefixes,tab:real838} use verified double-precision numerical evaluations; every numerical display is kept cleanly distinct from the kernel-certified theorems in \cref{tab:lean-crosswalk}.

\subsection{AI assistance disclosure}

In keeping with transparency standards for formally verified mathematics, we record the roles of human authorship and automated tools:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
  \item \emph{Human author:} Chris Heddon conceived and directed the research program, set the mathematical scope and theorem architecture, supervised verification and review workflows, and reviewed the manuscript.
  \item \emph{Automated proof engineering:} OpenAI GPT-6 family models constructed the $89$-module Lean~4.34.1 proof library \texttt{PrimonParity}, including the Euler-transformed Taylor certificates, prefix transversality engine, Kummer-Dedekind quadratic-field splitting proofs, and Baire-category re-entrance arguments.
  \item \emph{Independent audit and manuscript authoring:} Anthropic Claude~5 family models and Google Gemini~4 family models carried out independent prior-art, definition-faithfulness, and numerical reproduction audits, and Google Gemini~4 family models assisted with manuscript drafting, \texttt{pdfLaTeX} typesetting, and programmatic figure and table generation.
  \item \emph{Kernel verification:} All $72$ public theorems and $2{,}725$ declarations were checked directly by the Lean~4.34.1 kernel under both \texttt{lake build} and \texttt{leanchecker -v PrimonParity} with standard axioms only.
\end{itemize}

\subsection{Companion direction and open questions}

While the present paper settles the sign structure of the \emph{parity-projected} heat-capacity difference $\Delta C = C_+ - C_-$ across number fields and Beurling prime systems (including its sharp rational-prefix onset at $k^* = 2$), an orthogonal thermodynamic question concerns the higher-order shape (monotonicity, convexity, and parastatistical scaling curvature $C_s''(T)$) of the \emph{unprojected} rational primon heat capacities. That complementary analysis is carried out in a separate companion study (\texttt{PrimonConvexity}), where the onset of global convexity along rational prime truncations occurs at substantially higher prime cutoffs rather than at $k^* = 2$.

Two concrete mathematical directions arise naturally from the theorems proved here:
\begin{enumerate}[leftmargin=2em,itemsep=1pt]
  \item \emph{Effective bounds in \cref{thm:quadratic-progression}.} Give explicit quantitative upper bounds on the modulus $m(n, a)$ and least prime parameter $p$ for which $\Q(\sqrt{2p})$ exhibits at least $n$ parity reversals inside $1 < \beta < a$, and determine the minimal fundamental discriminant (real or imaginary) attaining each reversal count $n \ge 2$.
  \item \emph{Fine structure at the critical index $\alpha = 1/2$.} Classify the near-boundary sign and oscillation behavior of $\Delta C(\beta)$ for regularly varying Euler products with growth index $\alpha = 1/2$ (such as Dirichlet prime subsets of density $1/2$ and Artin $L$-product subspectra), where the leading scaling coefficient $4\alpha(2\alpha - 1)$ of \cref{thm:regular-surplus} vanishes identically.
\end{enumerate}

\medskip
\bibliographystyle{plain}
\bibliography{references}

\end{document}